\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=27mm,top=25mm,bottom=26mm]{geometry}
\usepackage{newpxtext}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newpxmath}
\usepackage[final]{microtype}
\usepackage[numbers,sort&compress]{natbib}

\usepackage{titlesec}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{flafter}
\titleformat{\section}{\normalfont\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.9ex plus .7ex minus .3ex}{1.3ex plus .2ex}
\titlespacing*{\subsection}{0pt}{2.1ex plus .5ex minus .2ex}{.8ex plus .2ex}
\newtheoremstyle{quiet}{9pt plus 2pt minus 1pt}{9pt plus 2pt minus 1pt}
  {\itshape}{}{\bfseries}{.}{.6em}{}
\theoremstyle{quiet}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Tcal}{\mathcal T}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\ellm}{\ell}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\maketitle}{%
  \begingroup\centering
  {\LARGE\@title\par}
  \vspace{.9em}
  {\small\@date\par}
  \endgroup
  \vspace{1.7em}
}
\makeatother
\title{Thermal balance and the amplifier\\entropy photon-number inequality}
\author{}
\date{21 October 2026}
\begin{document}
\maketitle
\begin{abstract}
The entropy photon number is the occupation of a thermal state with a given entropy per mode.
We give a variational argument for its sharp lower bound under amplification of two independent
finite-energy inputs, allowing correlations within each input group. The proof turns on an
agreement of signs: the creation port reverses a logarithmic-mean metric, and thermal relaxation
obeys the corresponding signed occupation balance. At a regularized entropy minimum, these two
facts cancel the energy corrections and force the thermal-balance defects to vanish. A
trace-norm Stein bound, obtained from thermal-attenuator smoothing, then closes the argument.
We also give a Gaussian spectral refinement, characterize Gaussian equality by a common
symplectic shape, and deduce a sharp correlation bound for the two outputs. The conjecture is
due to De Palma, Mari and Giovannetti; the variational framework and four-weight interpolation
are adapted from OpenAI's beam-splitter argument.
\end{abstract}

\begingroup\small
\noindent\textit{Acknowledgment and provenance.}
This manuscript emerged from an iterative, substantially autonomous research process involving
several AI systems, with successive rounds of dialogue, mathematical investigation, criticism
and rewriting coordinated through human direction. The mathematical development and writing
are AI-generated; established contributions are credited in the text.
\par\endgroup
\section{What amplification cannot avoid}\label{sec:introduction}

Feed vacuum into both ports of a quantum amplifier. The retained output is not vacuum:
an amplifier of gain \(G>1\) produces a thermal state with \(G-1\) photons per mode.
The pump supplies the energy; the canonical commutation relation fixes this spontaneous
contribution. Amplification has an entropy cost even when there is no input uncertainty to
amplify.

What happens when the inputs already have entropy? For thermal inputs the answer is
immediate: their occupations combine as \(Ga+(G-1)(b+1)\). The entropy photon-number inequality
asserts that this simple thermal calculation is the sharp lower bound for \emph{every}
pair of independent inputs with the same entropies. The inputs may be non-Gaussian, and the
modes within either input may be entangled. One scalar per input is nevertheless enough to
state the bound.

Let \(n\geq1\) be finite, let \(\Hh_n=\ell^2(\N_0^n)\), and write
\(N=\sum_{j=1}^n a_j^*a_j\) for total photon number. All logarithms are natural. The entropy
of a one-mode thermal state of mean occupation \(r\geq0\) is
\[
 g(r)=(r+1)\log(r+1)-r\log r,\qquad g(0)=0.
\]
Since \(g\) is strictly increasing, an \(n\)-mode state has a well-defined
\emph{entropy photon number}
\[
 \mathcal N_n(\rho)=g^{-1}\!\left(\frac{S(\rho)}n\right),
 \qquad S(\rho)=-\Tr\rho\log\rho.
\]
This is a thermal entropy coordinate, rather than an energy expectation. Finite energy makes
it finite, by \(S(\rho)\leq ng(\Tr\rho N/n)\).

Throughout, put \(K=G-1\). The gain-\(G\) two-mode squeezing unitary has retained
annihilation operators
\begin{equation}\label{eq:amplifier}
 c_j=\sqrt G\,a_j+\sqrt K\,b_j^*,\qquad 1\leq j\leq n.
\end{equation}
For the product input \(\rho_A\otimes\rho_B\), denote the retained state by
\(\Gamma_G(\rho_A,\rho_B)\). The product is between the two groups; there is no product
assumption within a group.

\begin{theorem}[Amplifier entropy photon-number inequality]\label{thm:amplifier}
For every finite \(n\geq1\), every \(G>1\), and independent finite-energy \(n\)-mode inputs,
\begin{equation}\label{eq:epni}
 \mathcal N_n\!\bigl(\Gamma_G(\rho_A,\rho_B)\bigr)
 \geq G\mathcal N_n(\rho_A)+K\bigl(\mathcal N_n(\rho_B)+1\bigr).
\end{equation}
Products of thermal states with a common mean within each group, and their coherent
displacements, attain equality.
\end{theorem}

The extra unit in \eqref{eq:epni} is the identity in \(bb^*=b^*b+I\). In particular, the
thermal reference output has mean
\begin{equation}\label{eq:thermal-mean}
 R=Ga+K(b+1).
\end{equation}
De Palma, Mari and Giovannetti formulated this amplifier conjecture \citep{DMG}.
The proof here adapts the regularized variational method and four-weight interpolation
of OpenAI's passive, beam-splitter argument \citep{OAI}. Its active part is the agreement
between a reversed thermal metric and a signed relaxation balance.

\subsection*{The argument before the machinery}

Suppose the bound fails. Match thermal references to the input entropies and subtract their
entropy tangent. The resulting functional has a negative value. We modify it just enough
to attain a minimum at states for which differentiation is legitimate: a downstream thermal
port supplies strict comparison slack, thermal replacement controls the output logarithm,
and a cubic moment penalty controls the input domains. Only the last penalty will tend to zero.

At the minimum, entropy curvature gives a logarithmic-mean comparison. The two thermal
occupation balances turn it into two weighted comparisons; independence supplies two
arithmetic variance comparisons. These are the four endpoints of an interpolation argument. The
interpolated metric reverses orientation at the creation port \(B\).

Now relax each input toward its own thermal reference. The amplifier carries this evolution
to the corresponding output relaxation precisely because the reference occupations obey
the signed balance in \eqref{eq:thermal-mean}. Entropy production in this relaxation is a
squared thermal-balance defect minus a centered-energy correction. Pairing the stationary
equations with the relaxation cancels all those corrections.

Equation \eqref{eq:cancellation} is where the two parts of the proof meet. The metric estimate
bounds the output defect by the input defects; stationarity gives the input defects a
strictly larger coefficient. They must vanish as the cubic penalty is removed. A thermal
Stein estimate then forces the minimizing inputs back to their thermal references, where the
entropy tangent is zero. The negative minimum has nowhere to go.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  font=\small,
  >=Stealth,
  every node/.style={align=center,inner sep=1pt},
  flow/.style={->,line width=.45pt,shorten >=3pt,shorten <=3pt}
]
  \node (interpolation) at (-3.6,0)
    {\textbf{Interpolation}\\[2pt]
     creation reverses the metric};
  \node (relaxation) at (3.6,0)
    {\textbf{Thermal relaxation}\\[2pt]
     signed occupation balance};
  \node (cancellation) at (0,-2.1)
    {\textbf{Cancellation \eqref{eq:cancellation}}};
  \draw[flow] (interpolation.south) -- (cancellation.north west)
    node[midway,below left,font=\footnotesize,inner sep=3pt]
      {defect estimate \eqref{eq:defect-estimate}};
  \draw[flow] (relaxation.south) -- (cancellation.north east)
    node[midway,below right,font=\footnotesize,inner sep=3pt]
      {covariance and stationarity};
  \node (rigidity) at (0,-3.3)
    {vanishing defects \(\longrightarrow\) thermal rigidity};
  \draw[flow] (cancellation.south) -- (rigidity.north);
\end{tikzpicture}
\caption{\small The two signs meet at the variational minimum. Covariant relaxation gives
the cancellation identity; interpolation controls the remaining defects. Strict comparison
slack forces those defects to vanish as the cubic penalty is removed.}
\label{fig:proof-mechanism}
\end{figure}

Sections \ref{sec:minimum}--\ref{sec:cancellation} develop this argument, and
Section \ref{sec:stein} completes it. The Stein estimate is also an independent statement
about approximate thermal balance. Section \ref{sec:gaussian} gives a separate Gaussian
proof and identifies its equality geometry. Section \ref{sec:correlations} explains what the
two marginal bounds say about correlations created by amplification.

\subsection*{The surrounding results}

The passive conjecture originated with Guha, Erkmen and Shapiro \citep{GES}. The quantum
entropy-power inequalities of K\"onig--Smith and De Palma--Mari--Giovannetti \citep{KS,DMG}
control an exponential of entropy; in general they do not recover the sharp value for
unequal thermal inputs. The one-mode constrained Gaussian optimizer \citep{DPTG} and its
product-basis diagonal multimode extension \citep{DPTGmulti} settle substantial restricted
cases. They do not allow two freely varying arbitrary multimode inputs.

Several established tools clarify different parts of the present proof. The shifted
logarithmic means are the detailed-balance metrics of Carlen--Maas \citep{CarlenMaas};
Gao--Rouz\'e's beam-splitter smoothing \citep{GaoRouze2024} supplies the analytic mechanism
behind the Stein estimate; and Bhatia--Jain's symplectic variational principle
\citep{BhatiaJain} makes the Gaussian equality argument transparent. We indicate where
each enters. The bosonic domains and the active-port identities still require their own
justifications.
\section{Entropy curvature in thermal coordinates}\label{sec:metrics}

Fix positive reference means and write
\[
 h(r)=g'(r)=\log(1+r^{-1}),\qquad
 \tau_r=(r+1)^{-n}e^{-h(r)N}.
\]
The factor \(1/h(r)\) converts an entropy-per-mode variation into an occupation variation.
For the thermal entropy function
\[
 F_G(s,t)=g\!\left(Gg^{-1}(s)+K\bigl(g^{-1}(t)+1\bigr)\right),
\]
put \(r_0=Gr_A+K(r_B+1)\) and \(h_s=h(r_s)\), for \(s=0,A,B\). At
\((s,t)=(g(r_A),g(r_B))\),
\begin{equation}\label{eq:tangent-coefficients}
 \partial_sF_G=\frac{Gh_0}{h_A},\qquad
 \partial_tF_G=\frac{Kh_0}{h_B}.
\end{equation}
Thus the natural entropy tangent is
\[
 \frac{S(\rho_C)-ng(r_0)}{h_0}
 -\frac G{h_A}\bigl(S(\rho_A)-ng(r_A)\bigr)
 -\frac K{h_B}\bigl(S(\rho_B)-ng(r_B)\bigr).
\]
When the references match the input entropies, a strict violation of \eqref{eq:epni}
makes this expression negative. We use this local tangent property; no global supporting-plane
claim is needed.

Entropy curvature introduces the logarithmic mean
\[
 \ellm(p,q)=\frac{p-q}{\log p-\log q},\qquad \ellm(p,p)=p.
\]
For a faithful state \(\rho=\diag(p_l)\), the relative-entropy Hessian has coordinate
weights \(1/\ellm(p_l,p_k)\). Its dual therefore has weights \(\ellm(p_l,p_k)\).
The thermal rates enter through the balance identity
\[
 (r+1)\tau_ra_j^*=ra_j^*\tau_r,
\]
which follows from the Gibbs form and \(Na_j^*=a_j^*(N+1)\).
We shall need the curvature form with its two spectral arguments shifted by these rates.
On centered observables, \(\Tr\rho Z=0\), use the normalization
\begin{align}
 B_{r,\rho}(Z)&=h(r)\sum_{l,k}\ellm(p_l,p_k)\abs{Z_{lk}}^2,
       \label{eq:bkm}\\
 M^\downarrow_{r,\rho}(Z)&=h(r)\sum_{l,k}
       \ellm(rp_l,(r+1)p_k)\abs{Z_{lk}}^2,
       \label{eq:metric-down}\\
 M^\uparrow_{r,\rho}(Z)&=h(r)\sum_{l,k}
       \ellm((r+1)p_l,rp_k)\abs{Z_{lk}}^2.
       \label{eq:metric-up}
\end{align}
The first form is the normalized Bogoliubov--Kubo--Mori form. The other two insert the
thermal downward and upward rates into its two spectral arguments.

This small change of weights is the geometric part of the proof. The ordered pair
\((r,r+1)\) has an orientation: adjunction changes it to \((r+1,r)\). More precisely,
\[
 M^\uparrow_{r,\rho}(Z)=M^\downarrow_{r,\rho}(Z^*).
\]
Monotonicity and homogeneity of the logarithmic mean also give
\begin{equation}\label{eq:metric-bounds}
 rB_{r,\rho}(Z)\leq M^\diamond_{r,\rho}(Z)
       \leq(r+1)B_{r,\rho}(Z),\qquad \diamond\in\{\downarrow,\uparrow\}.
\end{equation}
These are the frequency-shifted logarithmic means in the detailed-balance geometry of
Carlen--Maas \citep[Definition 5.7 and Lemma 5.8]{CarlenMaas}; adjunction reverses the
modular frequency. That finite-dimensional framework explains which metric to expect.
Appendices \ref{app:analytic} and \ref{app:domains} supply the infinite-dimensional
estimates used here. The hyperbolic coordinates needed to prove interpolation appear only
in Appendix \ref{app:interpolation}.
\section{Giving a negative minimum enough room}\label{sec:minimum}

The variational argument must do two jobs at once: retain a strict violation and make its
minimum regular enough to test against an unbounded relaxation generator. Three modifications
serve distinct purposes. The auxiliary attenuator creates slack in both occupation balances.
Thermal replacement bounds the output logarithm. The cubic penalty supplies the moments needed
for stationarity. We choose them in that order.

Assume \eqref{eq:epni} has a strict counterexample. We may first give it finite number support.
Indeed, finite-mode Gaussian unitaries have a linear energy bound, while energy balls are
trace-norm compact and entropy is continuous on them; normalized number cutoffs therefore
preserve a strict violation. Choose positive \(r_A,r_B\) close to the entropy photon numbers
of this witness. A zero input entropy causes no difficulty:
\(g(r)/h(r)\to0\) as \(r\downarrow0\), while the output reference remains at least \(K>0\).
Appendix \ref{app:analytic} gives the cutoff and continuity details.

\subsection*{Slack from a thermal port}

Mix the amplifier output with an independent thermal state of mean
\(r_D=r_0=Gr_A+K(r_B+1)\). Let \(u>0\) be the small transmission from this added port, and put
\[
 \lambda_A=(1-u)G,\qquad \lambda_B=(1-u)K,\qquad \lambda_D=u.
\]
Call the retained state \(\gamma\). Its annihilation operator has one creation port, so
\(\lambda_A-\lambda_B+\lambda_D=1\). The two corresponding occupation identities are
\begin{align}
 r_0&=\lambda_A r_A+\lambda_B(r_B+1)+\lambda_D r_D,
       \label{eq:balance-down}\\
 r_0+1&=\lambda_A(r_A+1)+\lambda_Br_B+\lambda_D(r_D+1).
       \label{eq:balance-up}
\end{align}
The added port contributes positively to both lines. Omitting its contribution leaves room
for a common factor \(1+\varepsilon\): any \(0<\varepsilon\leq u/(1-u)\) satisfies
\begin{align}
 (1+\varepsilon)\bigl[\lambda_A r_A+\lambda_B(r_B+1)\bigr]&\leq r_0,
       \label{eq:slack-down}\\
 (1+\varepsilon)\bigl[\lambda_A(r_A+1)+\lambda_Br_B\bigr]&\leq r_0+1.
       \label{eq:slack-up}
\end{align}
This is why the auxiliary state is thermal. It supplies comparison slack while contributing
no thermal-balance defect of its own.

For small \(u\), strong continuity of the downstream beam splitter, its uniform energy bound,
and entropy continuity preserve the negative entropy tangent. Choose \(\varepsilon>0\)
also small enough that adding the witness's finite relative-entropy penalty preserves
negativity. Both occupation slacks are strict at \(\varepsilon=0\).

\subsection*{Control of logarithms and moments}

Replace a small fraction of the output by its thermal reference:
\begin{equation}\label{eq:replacement}
 \rho_0=(1-\theta)\gamma+\theta\tau_{r_0},\qquad
 w_i=(1-\theta)\lambda_i\quad(i=A,B).
\end{equation}
Choose \(\theta>0\) small enough to retain the penalized negative witness and to satisfy
\begin{equation}\label{eq:theta}
 \theta\leq\frac{\varepsilon^2h_0r_0}{4(\varepsilon+2)}.
\end{equation}
This replacement gives a faithful output with a logarithm bounded by a linear number
operator. It also introduces a small centering error; \eqref{eq:theta} is chosen to absorb
that error later.

All these parameters are now fixed. With \(W_s=1+N_s\), minimize, for \(\zeta>0\),
\begin{equation}\label{eq:objective}
\begin{split}
 J_\zeta(\rho_A,\rho_B)
 ={}&\frac{S(\rho_0)-ng(r_0)}{h_0}
 -\sum_{i=A,B}\frac{w_i}{h_i}\bigl[S(\rho_i)-ng(r_i)\bigr]\\
 &+\varepsilon\sum_{i=A,B}\frac{w_i}{h_i}D(\rho_i\Vert\tau_{r_i})
 +\zeta\sum_{i=A,B}\Tr\rho_iW_i^3.
\end{split}
\end{equation}
Here \(D(\rho\Vert\sigma)=\Tr\rho(\log\rho-\log\sigma)\).
At the fixed finite-support witness, the cubic term tends to zero. Hence there is a fixed
\(c>0\) such that, for every sufficiently small \(\zeta\),
\begin{equation}\label{eq:negative-minimum}
 \inf J_\zeta\leq-c.
\end{equation}

Expanding the thermal relative entropy writes the objective, up to fixed constants, as
\[
 \frac{S(\rho_0)}{h_0}
 -\sum_i\frac{(1+\varepsilon)w_i}{h_i}S(\rho_i)
 +\varepsilon\sum_i w_i\Tr\rho_iN_i
 +\zeta\sum_i\Tr\rho_iW_i^3.
\]
The linear energy term dominates the logarithmic entropy bound. Upper sublevels therefore
have uniformly bounded energy, independently of \(\zeta\); at each fixed \(\zeta>0\) they
also have bounded third moment. Compactness, entropy continuity and lower semicontinuity
give an attained minimum.

At a minimum put \(H_s=-\log\rho_s\). Thermal replacement gives \(0\leq H_0\leq CW_0\)
as quadratic forms. Let \(T_i\) be the positive unital slice of an output observable against
the fixed other ports, so that \(\Tr\rho_iT_iZ=\Tr\gamma Z\). The Gaussian energy bound
then gives \(0\leq T_iH_0\leq C_iW_i\).

Replace output entropy by its supporting cross entropy against \(H_0\). This majorizes
\(J_\zeta\) and agrees with it at the minimum. The Gibbs variational principle identifies
each minimizing input as the Gibbs state of the form Hamiltonian
\[
\begin{split}
 K_i&=\frac{h_i}{(1+\varepsilon)w_i}
 \left[\frac{1-\theta}{h_0}T_iH_0
       +\varepsilon w_iN_i+\zeta W_i^3\right]\\
 &=k_iW_i^3+W_i^{1/2}B_iW_i^{1/2},
 \qquad k_i>0,\quad B_i\geq0\ \text{bounded}.
\end{split}
\]
Its form domain is \(D(W_i^{3/2})\) and its resolvent is compact. The useful gain in
regularity is seen directly from an eigenvector \(K_i\psi=v\psi\):
\[
 k_iW_i^{5/2}\psi
       =vW_i^{-1/2}\psi-B_iW_i^{1/2}\psi.
\]
Together with polynomial eigenvalue counting, this proves faithfulness and a finite fifth
number moment for the Gibbs state. Thus \(0\leq H_i\leq C_iW_i^3\), and the exact
Euler--Lagrange identity is
\begin{equation}\label{eq:euler}
 \frac{(1+\varepsilon)w_i}{h_i}H_i
 =\frac{1-\theta}{h_0}T_iH_0+\varepsilon w_iN_i+\zeta W_i^3+c_iI.
\end{equation}

The cubic term is there for the domains. A fifth moment propagates through the fixed
Gaussian unitary and permits the generator--logarithm pairing used below. Appendix
\ref{app:analytic} proves these assertions as form and weighted trace-class statements;
no identification with a merely formal operator sum is required.
\section{Four comparisons and one reversed metric}\label{sec:comparisons}

At the regularized minimum, two kinds of comparison are available. Entropy curvature
controls the logarithmic mean; independence controls the two arithmetic variances.
The occupation slacks turn the first comparison into two endpoint inequalities.
Interpolation assembles these four endpoints into the thermal metric.

Use subscripts \(s=0,A,B\) for the forms \eqref{eq:bkm}--\eqref{eq:metric-up} at the
minimizing states. For output tests centered in \(\rho_0\), set
\[
 L_iZ=\frac{T_iZ-\Tr(\gamma Z)I}{\sqrt{\lambda_i}}.
\]
The centering is with respect to \(\gamma\) inside the slice, and with respect to \(\rho_0\)
at the source.

\subsection*{The endpoints}

With the other input fixed, \eqref{eq:euler} cancels all linear terms in a variation:
\begin{equation}\label{eq:relative-entropy-variation}
 J_\zeta(\widetilde\rho_i)-J_\zeta(\rho_i)
 =\frac{(1+\varepsilon)w_i}{h_i}D(\widetilde\rho_i\Vert\rho_i)
       -\frac1{h_0}D(\widetilde\rho_0\Vert\rho_0)\geq0.
\end{equation}
For a traceless Hermitian finite-eigenblock perturbation \(A\), the input Hessian has
weights \(1/\ellm(p_{i,l},p_{i,k})\). Test the output relative entropy
by its Gibbs variational formula against a centered finite-eigenblock observable \(Z\).
Optimizing the resulting quadratic inequality over \(A\) yields
\begin{equation}\label{eq:bkm-comparison}
 B_i(L_iZ)\leq\frac{1+\varepsilon}{1-\theta}B_0(Z).
\end{equation}
The trace-zero approximation corrects the trace in one fixed diagonal entry; Hermitian
and anti-Hermitian parts give the complex version. Lemma \ref{lem:hessian} supplies the
full argument without differentiating output entropy in an unbounded direction.

The arithmetic comparisons use only independence. Write, on centered tests,
\[
 A_s^+(Z)=\Tr\rho_sZZ^*,\qquad A_s^-(Z)=\Tr\rho_sZ^*Z.
\]
Centered observables on distinct input ports are orthogonal in both inner products.
Projection onto the one-port subspaces, followed by the replacement mixture, gives
\begin{equation}\label{eq:arithmetic-comparisons}
 \sum_iw_iA_i^\pm(L_iZ)\leq A_0^\pm(Z).
\end{equation}
Finally, \eqref{eq:bkm-comparison} and the two occupation slacks give
\begin{align}
 w_Ar_AB_A(L_AZ)+w_B(r_B+1)B_B(L_BZ)&\leq r_0B_0(Z),
       \label{eq:weighted-down}\\
 w_A(r_A+1)B_A(L_AZ)+w_Br_BB_B(L_BZ)&\leq(r_0+1)B_0(Z).
       \label{eq:weighted-up}
\end{align}
The \(B\)-port rates occur in the opposite order. This is the same extra unit that
appeared in the thermal output occupation.

\subsection*{What interpolation transfers}

For coordinate weights \(X_s>0\), let
\[
 Q_{X,s}(Z)=\sum_\alpha X_s(\alpha)\abs{Z_\alpha}^2.
\]
Say that a family \(X=(X_s)\) satisfies \emph{comparison} when
\(Q_{X,0}(Z)\geq\sum_iw_iQ_{X,i}(L_iZ)\) on the source test space.
The needed interpolation statement has a simple logarithmic-mean form.

\begin{lemma}[Twisted logarithmic-mean transfer]\label{lem:twisted}
At every coordinate of every space let \(p,q,a,b>0\).
Assume every source test has finitely many values of
\((\log(p/q),\log(a/b))\), the source space is invariant under bounded scalar functions of
this pair, and its four endpoint forms are finite. If comparison holds for
\[
 p,\qquad q,\qquad
 \frac{a\ellm(p,q)}{\ellm(a,b)},\qquad
 \frac{b\ellm(p,q)}{\ellm(a,b)},
\]
then it holds for \(\ellm(ap,bq)/\ellm(a,b)\).
\end{lemma}

\begin{proof}
Absorb \(\ellm(p,q)\) into the fixed coordinate measure and put
\(x=\tfrac12\log(p/q)\), \(y=\tfrac12\log(a/b)\).
For \(f(t)=t/\sinh t\), with \(f(0)=1\), the normalized endpoints are
\(f(x)e^{\pm x}\) and \(f(y)e^{\pm y}\); the target is
\(f(x)f(y)/f(x+y)\). Apply Theorem \ref{thm:four-weights} with \(m=1\).
On the finitely many parameter values of a source test, any scalar multiplier agrees
with a bounded one, so the stated invariance suffices.
\end{proof}

The lemma is an algebraic rewriting of OpenAI's four-weight theorem \citep{OAI}.
Its final step is variational: an optimal splitting of the source test remains an
admissible splitting after a linear slice, and each image can only improve its quadratic
minimum by choosing its own splitting. The analytic work is to construct the positive
auxiliary weight that makes this minimum the desired logarithmic mean. Appendix
\ref{app:interpolation} does so with parallel sums and a Stieltjes representation, and
gives the full proof.

In our application \(p=p_l\) and \(q=p_k\). Choose
\[
 (a_0,b_0)=(r_0,r_0+1),\qquad
 (a_A,b_A)=(r_A,r_A+1),\qquad
 (a_B,b_B)=(r_B+1,r_B).
\]
Since \(\ellm(r,r+1)=1/h(r)\), the arithmetic endpoints are
\eqref{eq:arithmetic-comparisons}, and the other two are
\eqref{eq:weighted-down}--\eqref{eq:weighted-up}. The result is
\begin{equation}\label{eq:metric-comparison}
 w_AM_A^\downarrow(L_AZ)+w_BM_B^\uparrow(L_BZ)
       \leq M_0^\downarrow(Z).
\end{equation}
The creation port has reversed the metric.

One test-space detail matters. A centered finite-eigenblock observable is a finite block
minus its state mean times \(I\), so it may have an infinite identity tail. It still has only
finitely many values of \(\log(p_l/p_k)\). Every diagonal entry, including the tail, has
parameter zero; a parameter multiplier rescales all these entries by the same constant
and preserves centering. This verifies the source invariance required by the lemma.
It imposes no commutation between a conditional slice and the frequency multipliers.
The bounds \eqref{eq:metric-bounds} and \eqref{eq:bkm-comparison} extend
\eqref{eq:metric-comparison} to the completed centered spaces and to bounded observables.
\section{The same balance in the dynamics}\label{sec:balance}

The metric comparison becomes useful when applied to a functional that detects thermal
balance. We track coherent displacement separately from the centered defect.
For \(s=0,A,B\), put
\[
 \mu_{s,j}=\Tr\rho_s a_{s,j},\qquad d_{s,j}=a_{s,j}-\mu_{s,j}I,\qquad
 e'_s=\Tr\rho_sN_s-\abs{\mu_s}^2,\qquad
 \abs{\mu_s}^2=\sum_j\abs{\mu_{s,j}}^2.
\]
The two centered defects are
\begin{align}
 q^\downarrow_{s,j}(Z)
   &=(r_s+1)\Tr\rho_sd_{s,j}^*Z-r_s\Tr\rho_sZd_{s,j}^*,
       \label{eq:defect-down}\\
 q^\uparrow_{s,j}(Z)
   &=r_s\Tr\rho_sd_{s,j}Z-(r_s+1)\Tr\rho_sZd_{s,j}.
       \label{eq:defect-up}
\end{align}
Both defects vanish at the reference \(\tau_{r_s}\). Finite energy defines these pairings for bounded
\(Z\) by Hilbert--Schmidt factorization. They annihilate \(I\), and adjunction gives
\[
 q^\uparrow(Z)=-\overline{q^\downarrow(Z^*)},\qquad
 \norm{q^\uparrow}_{M^\uparrow,*}=\norm{q^\downarrow}_{M^\downarrow,*}.
\]
The conjugation keeps both functionals complex-linear. Here
\(\norm q_{M,*}=\sup_{M(Z)\leq1}\abs{q(Z)}\) on the centered test space.
For a vector of defects we sum the squared dual norms over modes.

\subsection*{How the defects pass through the amplifier}

The Heisenberg transformation and the occupation balances give
\begin{equation}\label{eq:defect-convolution}
 q^\downarrow_0
 =w_Aq^\downarrow_A\circ L_A-w_Bq^\uparrow_B\circ L_B
 +\theta(1-\theta)\overline{\mu_\gamma}
       \Tr[(\gamma-\tau_{r_0})\,\cdot\,],
\end{equation}
where \(\mu_{\gamma,j}=\Tr\gamma c_j\). This is a mode-indexed identity.
It contains the reversal from \eqref{eq:metric-comparison}, together with a minus sign
at the creation port.

To see why no additional commutator survives, pull a retained test through the unitary.
The coefficient left after subtracting the input defects is
\[
 r_0(\lambda_A-\lambda_B+\lambda_D)
       -\lambda_Ar_A-\lambda_B(r_B+1)-\lambda_Dr_D=0.
\]
The auxiliary thermal port has zero defect. The last term of
\eqref{eq:defect-convolution} is the centering error of the replacement mixture.
For unbounded ladders the commutation with discarded modes is justified by cutting off a
discarded operator in \emph{its own} number basis, where it still commutes with every
retained bounded test. Finite-energy factorization then passes to the limit. A cutoff in
the joint number would destroy that commutation. Appendix \ref{app:domains} gives the
precise weak identity.

Introduce the two total input defects
\[
 A_*^2=\sum_iw_i\sum_j\norm{q^\downarrow_{i,j}}_{M_i^\downarrow,*}^2,
 \qquad
 M_*^2=\sum_iw_i\abs{\mu_i}^2.
\]
The first measures centered thermal imbalance; the second records displacement.
By \eqref{eq:metric-comparison}, the first two terms in
\eqref{eq:defect-convolution} have dual norm at most \(A_*\).
For the remaining term, the scalar mixture map
\[
 J(Z)=\sqrt{\theta(1-\theta)}\,\Tr[(\gamma-\tau_{r_0})Z]
\]
is bounded by either arithmetic variance. Interpolating their logarithmic mean gives
\(\abs{J(Z)}^2\leq B_0(Z)/h_0\), hence
\(\abs{J(Z)}^2\leq M_0^\downarrow(Z)/(h_0r_0)\).
Also \((1-\theta)\abs{\mu_\gamma}^2\leq2M_*^2\). Thus
\[
 \norm{q^\downarrow_0}_{M_0^\downarrow,*}
       \leq A_*+\sqrt{\frac{2\theta}{h_0r_0}}\,M_*.
\]
Young's inequality and \eqref{eq:theta} yield
\begin{equation}\label{eq:defect-estimate}
 \norm{q^\downarrow_0}_{M_0^\downarrow,*}^2
       \leq A_*^2+\frac{\varepsilon}{2}(A_*^2+M_*^2).
\end{equation}

\subsection*{Relaxation with the right reference}

Consider the uncentered thermal relaxation generator
\begin{equation}\label{eq:thermal-generator}
 \mathcal L_rX=\sum_j\bigl[(r+1)\Dcal[a_j]X+r\Dcal[a_j^*]X\bigr],
 \qquad
 \Dcal[a]X=aXa^*-\tfrac12\{a^*a,X\}.
\end{equation}
It fixes \(\tau_r\). Set \(\delta_s=\mathcal L_{r_s}\rho_s\), and let \(\Phi_i\) be
the single-input channel dual to \(T_i\). Then
\begin{equation}\label{eq:generator-covariance}
 \delta_0=(1-\theta)\bigl[\Phi_A(\delta_A)+\Phi_B(\delta_B)\bigr].
\end{equation}
Thus relaxing both inputs at their reference occupations gives exactly the output
relaxation at \(r_0\).

The coefficient check explains why. In characteristic coordinates the generator has a
radial drift and isotropic diffusion proportional to \(r+\tfrac12\).
The drift is carried to the retained drift by the linear transformation. Each input's
diffusion contributes \(\lambda_s(r_s+\tfrac12)\), including the creation port, whose
quadrature reversal preserves Euclidean length. The total diffusion is correct because
\[
 \sum_{s=A,B,D}\lambda_s(r_s+\tfrac12)=r_0+\tfrac12.
\]
This identity uses \emph{both} the occupation balance and
\(\lambda_A-\lambda_B+\lambda_D=1\). The thermal auxiliary and replacement states are
stationary, which leaves \eqref{eq:generator-covariance}.

The calculation is first made on a number core or on Weyl tests.
For \(\Bcal_p=\{X:W^pXW^p\text{ is trace class}\}\), ladder estimates give
\(\mathcal L_r:\Bcal_{5/2}\to\Bcal_{3/2}\), and Gaussian channels are continuous at
both weights. The fifth moments at the minimum therefore make
\eqref{eq:generator-covariance} an identity in \(\Bcal_{3/2}\), rather than a formal
identity of unbounded expressions; see Appendix \ref{app:domains}.
\section{Where the two signs meet}\label{sec:cancellation}

We now have two facts about the same relaxation. Interpolation controls its thermal-balance
defect at the output. Covariance lets us insert the relaxation into the stationary equations.
To combine them, we need the exact relation between the defect and entropy production.

Normalize entropy production by \(\sigma_s=\Tr(\delta_sH_s)/h_s\). Then
\begin{equation}\label{eq:entropy-production}
 \sigma_s=\sum_j\norm{q^\downarrow_{s,j}}_{M_s^\downarrow,*}^2-(e'_s-nr_s).
\end{equation}
The centered-energy correction is essential: the thermal defect is not entropy production
by itself.

Here is the scalar calculation behind \eqref{eq:entropy-production}. In an eigenbasis of
\(\rho_s\), put
\[
 v_{lk}=\frac{\log(p_l/p_k)}{h_s},\qquad
 K_{lk}=(r_s+1)p_k-r_sp_l.
\]
The logarithmic mean gives
\[
 \frac{K_{lk}^2}{h_s\ellm(r_sp_l,(r_s+1)p_k)}
       =(1-v_{lk})K_{lk}.
\]
Consequently the defect norm is \(\sum_{j,l,k}(1-v_{lk})K_{lk}\abs{d_{j,lk}}^2\),
whereas the dissipator gives
\(\sigma_s=-\sum_{j,l,k}v_{lk}K_{lk}\abs{d_{j,lk}}^2\).
Their difference is
\[
 \sum_{j,l,k}K_{lk}\abs{d_{j,lk}}^2
       =(r_s+1)e'_s-r_s(e'_s+n)=e'_s-nr_s.
\]
The canonical extra unit appears once more.

Replacing \(a_j\) by \(d_j\) changes the generator only by a commutator with \(\rho_s\),
whose pairing with \(H_s\) vanishes. Restriction to centered tests does not change the
dual norm: the diagonal metric weight is \(p_l\), and the defect annihilates \(I\).
Finally, \(H_s\leq CW_s^3\) and the fifth moment make the sums absolutely convergent;
the crossed logarithmic terms require at most a fourth moment.
Lemma \ref{lem:entropy-production} identifies this matrix calculation with the weighted
trace pairing used in stationarity.

Pair \eqref{eq:euler} with \(\delta_i\), and use covariance
\eqref{eq:generator-covariance}. The pairing is legitimate because
\(W_i^{-3/2}H_iW_i^{-3/2}\) is bounded and
\(W_i^{3/2}\delta_iW_i^{3/2}\) is trace class. Since \(\Tr\delta_i=0\), the result is
\begin{equation}\label{eq:stationarity}
 0=\sigma_0-(1+\varepsilon)\sum_iw_i\sigma_i
       +\varepsilon\sum_iw_i\Tr\delta_iN_i+\zeta P,
 \qquad P=\sum_i\Tr\delta_iW_i^3.
\end{equation}
The remaining energy terms have simple forms:
\begin{align}
 \Tr\delta_iN_i&=-(e'_i-nr_i)-\abs{\mu_i}^2,
       \label{eq:number-drift}\\
 e'_0-nr_0&=\sum_iw_i(e'_i-nr_i)
       +\theta(1-\theta)\abs{\mu_\gamma}^2.
       \label{eq:centered-energy}
\end{align}
The second identity uses independence and the signed occupation balance. Substituting
\eqref{eq:entropy-production}, \eqref{eq:number-drift} and \eqref{eq:centered-energy}
into stationarity cancels every centered-energy term:
\begin{equation}\label{eq:cancellation}
\begin{split}
 0={}&\norm{q^\downarrow_0}_{M_0^\downarrow,*}^2
       -(1+\varepsilon)A_*^2-\varepsilon M_*^2\\
    &-\theta(1-\theta)\abs{\mu_\gamma}^2+\zeta P.
\end{split}
\end{equation}

What disappeared is exactly the occupation correction separating entropy production from
the squared defect. Its coefficients cancel because relaxation and the thermal metric
use the same ordered pair of rates, reversed at the same creation port. Interpolation
now bounds the positive output term by the input defects, while the factor
\(1+\varepsilon\) makes their negative coefficient strictly larger. The auxiliary
thermal slack has become strictness in the final estimate.

The cubic penalty has only a uniformly bounded \emph{upper} drift. Direct calculation gives
\[
 \mathcal L_r^*(W^3)
 =-3N^3+3\bigl((n+2)r-1\bigr)N^2
       +\bigl((9n+6)r-1\bigr)N+7nr.
\]
Its leading coefficient is negative, so its supremum over nonnegative integers is finite.
Thus \(P\leq C\), independently of \(\zeta\). Combining \eqref{eq:cancellation} with
\eqref{eq:defect-estimate} proves
\begin{equation}\label{eq:defects-vanish}
 A_*^2+M_*^2\leq\frac{2C\zeta}{\varepsilon}\longrightarrow0.
\end{equation}
No uniform fifth-moment bound as \(\zeta\downarrow0\) was used.

There is a useful interpretation of the quantity forced to zero. If
\[
 \mathcal I_r(\rho)
       =-\Tr(\mathcal L_r\rho)(\log\rho-\log\tau_r)
\]
is thermal relative-entropy production, then \eqref{eq:entropy-production} and the number
drift give
\[
 \frac{\mathcal I_r(\rho)}{h(r)}
       =\sum_j\norm{q^\downarrow_j}_{M^\downarrow,*}^2+\abs{\mu}^2.
\]
The minimizing inputs are approaching zero total thermal entropy production.
To turn that statement into a contradiction, we next turn balance into distance.
\section{From thermal balance to trace distance}\label{sec:stein}

An exact thermal-balance equation determines the thermal state. A quantitative version
should say how far a state can be from thermal equilibrium when that equation is nearly
satisfied. The following estimate does so directly in trace norm. It is independent of the
amplifier inequality and applies even at the vacuum reference.

\begin{theorem}[Thermal Stein bound]\label{thm:stein}
Let \(n<\infty\), \(r\geq0\), and let \(\rho\) be an \(n\)-mode finite-energy state.
Write \(\tau_r\) for the product thermal state, with \(\tau_0\) the vacuum, and define
the trace-class residuals
\[
 R_j=(r+1)\rho a_j^*-ra_j^*\rho,\qquad \delta_j=\norm{R_j}_1.
\]
Then
\begin{equation}\label{eq:stein-bound}
 \norm{\rho-\tau_r}_1
 \leq\pi\kappa_r\sum_{j=1}^n\delta_j
 \leq\pi\sqrt{\frac n{r+1}}
       \left(\sum_{j=1}^n\delta_j^2\right)^{1/2},
\end{equation}
where, for the one-mode thermal state \(\omega_r\),
\[
 \kappa_r=\frac{\mathbb E_{\omega_r}\sqrt{N+1}}{r+1}
       \leq\frac1{\sqrt{r+1}}.
\]
The norm is the full trace norm. No value of the input energy enters the constant.
\end{theorem}

The idea is to relax a \emph{test observable}. Let \(P_t\) be the Heisenberg thermal
attenuator of transmission \(e^{-t}\). Thermal noise smooths its bounded observables:
\[
 \norm{[a_j,P_tZ]}_\infty,\ \norm{[a_j^*,P_tZ]}_\infty
       \leq\kappa_r\sqrt{\frac{e^{-t}}{1-e^{-t}}}\,\norm Z_\infty.
\]
The generator can be written in terms of \(R_j\) and \(R_j^*\), so these commutators
bound the derivative of \(\Tr\rho P_tZ\). Integrating from \(\rho\) to equilibrium gives
the theorem. The constant \(\pi\) is the integral of the smoothing kernel:
\[
 \int_0^\infty\sqrt{\frac{e^{-t}}{1-e^{-t}}}\,dt=\pi.
\]
The singularity at time zero is integrable.

The smoothing mechanism is inherited from Gao--Rouz\'e
\citep[Proposition 6.4, Eqs.\ (110)--(117) of the preprint]{GaoRouze2024}.
Appendix \ref{app:stein-proof} supplies its bounded-observable extension, the normal-slice
interpretation, and the finite-energy closure. In particular, the proof does not place an
arbitrary finite-energy state in the generator domain.

For use at the variational minimum, we pass from the weighted centered defects to the
ordinary residuals. Put \(\mu_j=\Tr\rho a_j\) and
\(\alpha^2=\sum_j\norm{q^\downarrow_j}_{M^\downarrow,*}^2\).
If \(r>0\), \(\rho\) is faithful and these dual norms are finite, the trace-class
operator \(Q_{c,j}\) representing \(q^\downarrow_j\) satisfies
\[
 \delta_{c,j}:=\norm{Q_{c,j}}_1
       \leq\sqrt{h(r)(r+1)}\,\norm{q^\downarrow_j}_{M^\downarrow,*}.
\]
Since \(R_j=Q_{c,j}+\overline{\mu_j}\rho\), Theorem \ref{thm:stein} gives
\begin{equation}\label{eq:stein-centered}
 \norm{\rho-\tau_r}_1
       \leq\pi\sqrt n\left(\sqrt{h(r)}\,\alpha
                    +\frac{\abs\mu}{\sqrt{r+1}}\right).
\end{equation}

\begin{proof}[Completion of the amplifier proof]
Write \(\alpha_i^2=\sum_j\norm{q^\downarrow_{i,j}}_{M_i^\downarrow,*}^2\).
The weights \(w_A,w_B\) are fixed and positive. Hence
\eqref{eq:defects-vanish} and \eqref{eq:stein-centered} imply, for both minimizing inputs,
\[
 \norm{\rho_i-\tau_{r_i}}_1=O(\sqrt\zeta).
\]
This is convergence along the full sequence. The thermal input references produce
\(\tau_{r_0}\), so continuity of the channel gives the corresponding output convergence.

Trace convergence alone would not suffice for the entropies. The uniform first-energy
bounds from Section \ref{sec:minimum} supply precisely that final step, by
Lemma \ref{lem:energy-continuity}. All three entropies converge, and the entropy portion
of \eqref{eq:objective} tends to zero. Its relative-entropy and cubic-moment penalties
are nonnegative. Therefore
\[
 \liminf_{\zeta\downarrow0}J_\zeta\geq0,
\]
contradicting the fixed negative bound \eqref{eq:negative-minimum}.
This proves Theorem \ref{thm:amplifier}.
\end{proof}
\section{Gaussian equality remembers the shape}\label{sec:gaussian}

Gaussian entropy sees symplectic eigenvalues. An amplifier adds covariance matrices.
These are different kinds of information: the first forgets the squeezing frame, while
the second is sensitive to how the frames meet. The equality condition records exactly
the information the entropy has forgotten.

The Gaussian-input inequality is already recorded in the Gaussian-optimizer literature
\citep{GaussianReview}; a Gaussian proof for the passive counterpart appears in
\citep[Appendix A.8]{DePalmaThesis}. Here we give a spectral refinement and a direct
equality classification, independently of Theorem \ref{thm:amplifier}.

Use interleaved quadratures \(R=(Q_1,P_1,\ldots,Q_n,P_n)^T\), with
\[
 \Omega=\bigoplus_{j=1}^n
       \begin{pmatrix}0&1\\-1&0\end{pmatrix},
 \qquad T=\bigoplus_{j=1}^n\diag(1,-1).
\]
The covariance convention is
\(V_{jk}=\tfrac12\langle\{R_j-d_j,R_k-d_k\}\rangle\), so a physical covariance has
symplectic eigenvalues \(\nu_j\geq\tfrac12\). Order them increasingly. With \(V_A,V_B\)
the input covariances, Williamson form writes
\[
 V=S\!\left(\bigoplus_{j=1}^n\nu_jI_2\right)S^T,\qquad S\Omega S^T=\Omega.
\]
The thermal occupations are \(\nu_j-\tfrac12\); \(S\) records the squeezing and mixing.
The amplifier gives
\[
 W=TV_BT,\qquad V_C=GV_A+KW.
\]
The reversal \(T\Omega T=-\Omega\) preserves the symplectic eigenvalues of \(V_B\).
Displacements are unrestricted and do not affect entropy.

Even one mode shows why shape matters. Take
\[
 V_A=\tfrac12I_2,\qquad W=\tfrac12\diag(e^{2t},e^{-2t}).
\]
Both inputs are pure, but for \(t\ne0\),
\[
 \nu(V_C)=\tfrac12\sqrt{(G+Ke^{2t})(G+Ke^{-2t})}
       >\tfrac12(G+K).
\]
Thus \(S(\rho_C)>g(K)\). The two zero input entropies conceal a mismatch of squeezing.
Equality will require the two effective covariance ellipses to have the same normalized
shape, although their thermal scales may differ.

For the general statement put
\[
 \alpha_j=\nu_j(V_A)-\tfrac12,\qquad
 \beta_j=\nu_j(V_B)-\tfrac12,
\]
and define the entropy occupations
\[
 a=g^{-1}\!\left(\frac1n\sum_jg(\alpha_j)\right),\qquad
 b=g^{-1}\!\left(\frac1n\sum_jg(\beta_j)\right).
\]
Recall that \(S(\rho)=\sum_jg(\nu_j(V)-\tfrac12)\).

\begin{theorem}[Gaussian refinement and equality]\label{thm:gaussian}
For independent finite-energy \(n\)-mode Gaussian inputs,
\[
 \frac1nS(\rho_C)
 \geq\frac1n\sum_{j=1}^n g\bigl(G\alpha_j+K(\beta_j+1)\bigr)
 \geq g\bigl(Ga+K(b+1)\bigr).
\]
Equality between the first and last terms holds if and only if there exist
\(\nu_A,\nu_B\geq\tfrac12\) and a common positive symmetric symplectic matrix \(M\) such that
\begin{equation}\label{eq:gaussian-shape}
 V_A=\nu_AM,\qquad TV_BT=\nu_BM.
\end{equation}
Equivalently, for one real symplectic matrix \(S\),
\[
 V_A=\nu_ASS^T,\qquad V_B=\nu_B(TST)(TST)^T.
\]
Both input displacements are arbitrary. For \(n\geq2\), each input group must have a
flat symplectic spectrum, but the two groups may have different occupations. The common
\(S\) may include squeezing, passive mixing and correlations among modes.
\end{theorem}

\begin{proof}
There are two steps: compare the ordered symplectic spectra, then average their entropy
coordinates. Equality in the second step will flatten each input spectrum; equality in
the first will then match the covariance shapes.

\emph{Spectral comparison.}
Bhatia--Jain's variational principle \citep[Theorem 5(i), Eq.\ (21)]{BhatiaJain} states
that, for a positive definite \(2n\times2n\) matrix \(A\),
\[
 2\sum_{j=1}^k\nu_j(A)
       =\min_{X^T\Omega X=\Omega_k}\operatorname{tr}(X^TAX),
       \qquad 1\leq k\leq n.
\]
Apply this to \(GV_A+KW\). The minimum of a sum is at least the sum of the minima, so
\[
 \sum_{j\leq k}\nu_j(V_C)
       \geq G\sum_{j\leq k}\nu_j(V_A)+K\sum_{j\leq k}\nu_j(V_B).
\]
Subtracting \(k/2\) gives prefix-sum dominance for the increasing photon vectors.
The entropy function transfers this order because
\[
 g(u)=\int_0^\infty\frac{\min(u,t)}{t(t+1)}\,dt,
 \qquad
 \sum_j\min(x_j,t)=\min_{0\leq k\leq n}
       \left(\sum_{j\leq k}x_j+(n-k)t\right)
\]
for increasing \(x_1,\ldots,x_n\). Hence
\[
 S(\rho_C)\geq\sum_jg\bigl(G\alpha_j+K(\beta_j+1)\bigr).
\]

\emph{Strict averaging in entropy coordinates.}
The required scalar fact is strict joint convexity, on the closed quadrant, of
\[
 F(s,t)=g\bigl(Gg^{-1}(s)+K(g^{-1}(t)+1)\bigr).
\]
A useful way to check it is to expose the small correction to a linear function.
For \(x>0\) put \(p(x)=x(x+1)g'(x)\). Integrating
\(g'(x)=\int_0^1(x+u)^{-1}\,du\) gives the continuous identity
\[
 p(x)=x+\tfrac12-\kappa(x),\qquad
 \kappa(x)=\int_0^1\frac{u(1-u)}{x+u}\,du.
\]
The function \(\kappa\) is positive and strictly decreasing, with \(\kappa(0)=1/2\).
For this calculation write \(a=g^{-1}(s)\), \(b=g^{-1}(t)\) and \(R=Ga+K(b+1)\).
The linear parts cancel, leaving
\[
 \Delta:=p(R)-Gp(a)-Kp(b)
       =G\kappa(a)+K\kappa(b)-\kappa(R)
       >K\bigl(\kappa(a)+\kappa(b)\bigr)>0,
\]
since \(R>a\). This remains true when either occupation is zero.
In the open quadrant,
\begin{align*}
 F_{ss}&=\frac{Gg'(R)}{g'(a)^2}
       \left(\frac1{p(a)}-\frac G{p(R)}\right),\\
 F_{tt}&=\frac{Kg'(R)}{g'(b)^2}
       \left(\frac1{p(b)}-\frac K{p(R)}\right),\\
 \det\nabla^2F&=
       \frac{GKg'(R)^2\Delta}{g'(a)^2g'(b)^2p(a)p(b)p(R)}>0.
\end{align*}
Thus the Hessian is positive definite. On \(s=0,t>0\), the same formula for \(F_{tt}\)
gives positive edge curvature; on \(t=0,s>0\), the formula for \(F_{ss}\) does so.
Continuity at the origin completes strict convexity on the closed quadrant: a nonconstant
segment either enters the open quadrant or lies on one of these strictly convex edges.

Jensen now proves the second inequality. Equality forces all pairs
\((\alpha_j,\beta_j)\) to be identical, so each input spectrum is flat:
\(\nu_j(V_A)=\nu_A\), \(\nu_j(V_B)=\nu_B\).

\emph{Recovering the shape.}
Put \(q=G\nu_A+K\nu_B\). The \(k=1\) spectral comparison gives
\(\nu_j(V_C)\geq q\) for every \(j\). Equality in entropy and strict monotonicity of
\(g\) force all output symplectic eigenvalues to equal \(q\). Therefore
\[
 (\det V_A)^{1/(2n)}=\nu_A,\qquad
 (\det W)^{1/(2n)}=\nu_B,\qquad
 (\det V_C)^{1/(2n)}=q.
\]
Minkowski's determinant inequality for \(X=GV_A\), \(Y=KW\) is an equality.
Its equality condition can be seen directly. If \(\lambda_j\) are the eigenvalues of
\(X^{-1/2}YX^{-1/2}\), Jensen's inequality for the strictly convex function
\(z\mapsto\log(1+e^z)\) gives
\[
 \frac1{2n}\sum_{j=1}^{2n}\log(1+\lambda_j)
       \geq\log\!\left(1+\prod_{j=1}^{2n}\lambda_j^{1/(2n)}\right).
\]
Equality requires all \(\lambda_j\) to agree. Thus \(X,Y\) are proportional and
\(V_A/\nu_A=W/\nu_B=M\). Williamson form makes \(M\) positive symmetric symplectic.

Conversely, \eqref{eq:gaussian-shape} gives \(V_C=qM\), whose symplectic eigenvalues
are all \(q\); both inequalities are equalities. This proves both directions, including
the pure boundary.
\end{proof}

For several modes, equality requires two agreements: constant occupations within each
input group, and matching effective covariance shapes between groups. Different thermal
occupations and correlations within a group are both compatible with equality.
\section{Where the output entropy goes}\label{sec:correlations}

The squeezer is unitary on its two output groups \(C,D\). It preserves their joint
entropy, even though each marginal entropy may increase. The difference is correlation.
Applying the amplifier bound to both ports gives an input-entropy benchmark for how much
correlation must be created.

\begin{corollary}\label{cor:correlations}
Let \(C,D\) be the two outputs of the gain-\(G\) squeezer, and put
\(a=\mathcal N_n(\rho_A)\), \(b=\mathcal N_n(\rho_B)\).
For independent finite-energy inputs,
\[
\begin{split}
 I(C:D)\geq n\bigl[&
       g(Ga+K(b+1))+g(Gb+K(a+1))\\
       &-g(a)-g(b)\bigr].
\end{split}
\]
The thermal pair \(\rho_A=\tau_a,\rho_B=\tau_b\) attains the bound.
In particular, independent pure inputs generate
at least \(ng(K)\) entropy of entanglement.
\end{corollary}

\begin{proof}
Apply Theorem \ref{thm:amplifier} to each marginal and use
\(S(CD)=S(A)+S(B)\), by independence and unitarity.
For pure inputs the joint output is pure, so either marginal entropy is its entropy of
entanglement. Vacuum inputs attain the stated minimum.
\end{proof}

The thermal calculation already gives the value on the right. The content of the
corollary is that arbitrary independent inputs with those entropies cannot reduce it.
For pure inputs, the familiar product of two-mode squeezed vacua gives the minimum:
additional structure in a pure input cannot lower the entanglement produced at this gain.
This is a two-marginal consequence of the entropy inequality, rather than a separate
channel-optimization theorem or a claim of priority for the Gaussian case.

Independence is indispensable, even among separable Gaussian states. Let \(z\) be a
circular complex Gaussian with \(\mathbb E\abs z^2=v>0\), and prepare a mixture of coherent
pairs with amplitudes
\[
 \sqrt K\,z,\qquad -\sqrt G\,\overline z.
\]
Their retained displacements cancel exactly. Every pair has the same retained covariance,
so the output is \(\tau_K\), while the input marginals are thermal with means \(Kv\)
and \(Gv\). Substituting these marginals into the independent-input formula would give
\(K+2GKv>K\). Classical correlation between the ports has already defeated that formula;
separability cannot replace independence.

The Gaussian equality classification leaves general non-Gaussian equality open.
The variational proof excludes strict violations by forcing its own minima toward thermal
references; it does not classify arbitrary equality inputs. A quantitative EPnI stability
estimate would also need a link from entropy deficit to balance residual, which the
thermal Stein estimate alone does not provide.
\appendix
\section{Analytic foundations of cubic regularization}
\label{app:analytic}

The regularized minimum must provide more than a state at which the
objective is smallest: it must also justify the unbounded operators that
enter the proof. We establish those facts here. The energy-cutoff,
Gibbs-majorant and entropy-Hessian framework follows OpenAI's
beam-splitter argument \citep{OAI}; we give the active Gaussian domain estimate
and the cubic version used in the main text.

Throughout this appendix, the mode counts and Gaussian parameters are
finite and fixed. Constants may depend on them and, at a regularized
minimum, on the fixed positive regularization parameter. We assert no
uniform high-moment bound as that parameter tends to zero.

\begin{lemma}[Energy compactness and entropy continuity]
\label{lem:energy-continuity}
On the $n$-mode Fock space, put $N=\sum_j a_j^*a_j$ and $W=1+N$.
For every $E<\infty$, the states with $\Tr\rho N\le E$ form a compact
set in trace norm, and entropy is continuous on this set. Normalized
number cutoffs converge in trace norm and entropy, with bounded energy.
\end{lemma}
\begin{proof}
Let $P_K=\one_{N\le K}$ and
$q=\Tr\rho(I-P_K)\le E/(K+1)$. Hilbert--Schmidt factorization bounds
the two off-diagonal blocks together in trace norm by $2\sqrt q$.
The energy ball is therefore uniformly approximable by finite-dimensional
corners. It is closed because number expectation is lower semicontinuous,
and hence it is compact.

To control entropy, use the thermal variational bound
$S(\omega)\le ng(\Tr\omega N/n)$. Pinching into $P_K$ and its
complement increases entropy by a number in $[0,h_2(q)]$, where $h_2$ is
the binary entropy; this follows from the binary flag isometry and the
Araki--Lieb inequality. The normalized tail has weighted entropy at most
$qng(E/(nq))$, interpreted as zero when $q=0$. Thus the difference between
$S(\rho)$ and the entropy of its low corner, weighted by $1-q$, is at
most
\[
 h_2(q)+qng(E/(nq)),
\]
uniformly tending to zero as $K\to\infty$. The weighted low-corner
entropy is a continuous finite-dimensional function, including at zero
mass. This proves entropy continuity on the energy ball.

Normalizing the low corner changes its energy by at most the factor
$(1-q)^{-1}$. Its entropy has the same limit, since
$q\log\rank P_K=O(K^{-1}\log K)$.
\end{proof}

\begin{lemma}[Gaussian graph and weighted-channel bounds]
\label{lem:gaussian-graph}
Let $U$ be a finite composition of passive rotations and finite two-mode
squeezers on $q$ modes, with
\[
 U^*a_iU=\sum_l(\alpha_{il}a_l+\beta_{il}a_l^*).
\]
For every integer $k\ge0$, both $U$ and $U^*$ are bounded on the graph
space $D(W^{k/2})$. If
$L=\max_i\sum_l(|\alpha_{il}|+|\beta_{il}|)$, one admissible bound is
\[
 \norm{W^{k/2}U\psi}^2
 \le C_{q,k,L}^2\norm{W^{k/2}\psi}^2,
 \qquad
 C_{q,k,L}^2=1+\sum_{j=1}^k
 \left\{\begin{matrix}k+1\\j+1\end{matrix}\right\}
 q^jL^{2j}j^j.
\]
For $p\in\tfrac12\N_0$, set
\[
 \Bcal_p=\{X:W^pXW^p\in\Tcal_1\},\qquad
 \norm{X}_p=\norm{W^pXW^p}_1.
\]
Then
\[
 \norm{\Tr_{\rm env}(UXU^*)}_p\le C_p\norm{X}_p.
\]
\end{lemma}
\begin{proof}
On total occupation $M$, the sum of squared norms of all annihilator
words of length $j$ equals $M(M-1)\cdots(M-j+1)$. The Stirling identity
therefore expresses $\norm{W^{k/2}\psi}^2$ as a sum of these word norms
with coefficients
$\left\{\begin{smallmatrix}k+1\\j+1\end{smallmatrix}\right\}$.
A mixed ladder word of length $j$ has a fixed occupation shift, injective
on its nonzero images, and squared coefficient at most
$(M+j)^j\le j^j(M+1)^j$. Expanding each transformed word, whose
coefficient absolute sum is at most $L^j$, gives the stated estimate.

The domain argument comes before applying this calculation to a full
composition. On finite-particle vectors, an elementary squeezer has
images that are finite ladder polynomials applied to its vacuum series
\[
 \operatorname{sech}(t)\sum_{m\ge0}(\pm\tanh t)^m|m,m\rangle.
\]
These images have every number moment. Graph-norm approximation and
closedness of $W^{k/2}$ extend the estimate to the full domain; passive
factors preserve that domain. Apply this reasoning to each factor first,
then expand the Bogoliubov coefficients of the composition and close the
resulting estimate. This proves the asserted graph-space bounds.

For the channel estimate, write
$X=W_{\rm tot}^{-p}TW_{\rm tot}^{-p}$. The operator
$K_p=(W_0^p\otimes I)UW_{\rm tot}^{-p}$ is bounded, since it factors as
\[
 K_p=
 \bigl[(W_0^p\otimes I)W_{\rm tot}^{-p}\bigr]
 \bigl[W_{\rm tot}^pUW_{\rm tot}^{-p}\bigr].
\]
The first factor is a contraction in the number basis; the second is
bounded by the graph estimate with $k=2p$. Partial-trace contractivity
applied to $K_pTK_p^*$ proves the weighted bound. In particular, the
channel preserves finite fifth moments. For product inputs,
$W_{\rm tot}^s\le\prod_iW_i^s$ in the common number basis, so finite
fifth moments of each factor suffice.
\end{proof}

\begin{lemma}[Gibbs regularity and a moment gain]
\label{lem:gibbs-regularity}
Let $m\ge1$ be an integer, $k>0$, and $B\ge0$ bounded. The closed form
\[
 q_K(\psi)=k\norm{W^{m/2}\psi}^2
             +\norm{B^{1/2}W^{1/2}\psi}^2,
 \qquad D(q_K)=D(W^{m/2}),
\]
defines a positive self-adjoint operator $K$ with compact inverse.
Its Gibbs state $\omega=e^{-K}/\Tr e^{-K}$ is faithful, has
$\Tr\omega W^{2m-1}<\infty$, and uniquely minimizes
$\Tr\sigma K-S(\sigma)$ over states with finite $m$th number moment.
\end{lemma}
\begin{proof}
Put $C=kI+W^{(1-m)/2}BW^{(1-m)/2}$. Then
$kI\le C\le(k+\norm{B})I$ and
$q_K(\psi)=\norm{C^{1/2}W^{m/2}\psi}^2$. This proves closedness and
gives
\[
 K^{-1}=W^{-m/2}C^{-1}W^{-m/2}.
\]
The inverse is compact. By the min--max principle,
\[
 \#\{j:\nu_j\le R\}
 \le\rank\one_{W^m\le R/k},
\]
and the right-hand side grows polynomially. It follows that
$\sum_je^{-\nu_j}(1+\nu_j)^a<\infty$ for every fixed $a\ge0$.

Let $K\psi=\nu\psi$ with $\norm{\psi}=1$. Then
$\psi\in D(W^{m/2})$. Test the form eigenrelation against each number
vector and multiply the coordinate equation by $W^{-1/2}$ to obtain
\[
 kW^{m-1/2}\psi=\nu W^{-1/2}\psi-BW^{1/2}\psi.
\]
The right-hand side is square summable, so this coordinate identity also
establishes the required domain membership. Moreover,
\[
 \norm{W^{m-1/2}\psi}
 \le k^{-1}\bigl(\nu+\norm{B}\sqrt{\nu/k}\bigr),
\]
because $\norm{W^{m/2}\psi}^2\le\nu/k$. Summing the squared norms
with Gibbs weights proves the stated moment bound. The argument is in
weak form; it does not identify $D(K)$ with the domain of a formal
operator sum.

The upper form bound $K\le(k+\norm{B})W^m$ makes all terms in
\[
 \Tr\sigma K-S(\sigma)
 =D(\sigma\Vert\omega)-\log\Tr e^{-K}
\]
finite on the stated class. Relative-entropy nonnegativity and its
equality case prove uniqueness. The Gibbs state itself belongs to that
class because $2m-1\ge m$.
\end{proof}

We apply this lemma with $m=3$. Interpret
$\zeta\Tr\rho_iW_i^3$ as $+\infty$ outside its moment domain.
For fixed positive parameters, expansion of the thermal relative entropy
writes the objective, up to a fixed constant, as
\[
 \frac{S(\rho_0)}{h_0}
 -\sum_i\frac{(1+\varepsilon)w_i}{h_i}S(\rho_i)
 +\varepsilon\sum_iw_i\Tr\rho_iN_i
 +\zeta\sum_i\Tr\rho_iW_i^3.
\]
The bound
$S(\rho_i)\le ng(\Tr\rho_iN_i/n)
 =O(\log(1+\Tr\rho_iN_i))$
shows that each upper sublevel has bounded input energy independently of
$\zeta$, and bounded cubic moment at each fixed $\zeta>0$. The preceding
lemmas, entropy continuity and lower semicontinuity of positive number
moments give an attained minimum. A fixed finite-support negative witness
gives a negative upper bound independent of sufficiently small $\zeta$.

At a minimum, $\rho_0\ge\theta\tau_{r_0}$ implies
$0\le H_0=-\log\rho_0\le CW_0$ as forms, by operator monotonicity of
the logarithm. Increasing bounded spectral truncations define the positive
slice $T_iH_0$, and the energy graph bound gives
$0\le T_iH_0\le C_iW_i$. Replacing output entropy by its supporting
cross entropy against $H_0$ majorizes the objective and agrees with it at
the minimum. Thus each input minimizes a Gibbs functional with form
Hamiltonian
\[
 \begin{split}
 K_i&=\frac{h_i}{(1+\varepsilon)w_i}
 \left[\frac{1-\theta}{h_0}T_iH_0
       +\varepsilon w_iN_i+\zeta W_i^3\right]\\
 &=k_iW_i^3+W_i^{1/2}B_iW_i^{1/2},
 \qquad B_i\ge0\text{ bounded}.
 \end{split}
\]
The lemma identifies $\rho_i=e^{-K_i}/\Tr e^{-K_i}$. Every input is
therefore faithful, has finite fifth moment, and satisfies
$0\le H_i\le C_iW_i^3$. Its exact form identity is
\[
 \frac{(1+\varepsilon)w_i}{h_i}H_i
 =\frac{1-\theta}{h_0}T_iH_0
   +\varepsilon w_iN_i+\zeta W_i^3+c_iI.
\]
The graph bound gives a finite fifth moment for the output as well.

\begin{lemma}[Hessian duality and density]
\label{lem:hessian}
A centered finite-eigenblock test means a finite matrix block minus its
state mean times $I$; it may have a constant identity tail. At such a
minimum, define
\[
 \ellm(a,b)=\frac{a-b}{\log a-\log b},\qquad
 \ellm(a,a)=a,\qquad
 \norm{Z}_s^2=h_s\sum_{l,k}
       \ellm(p_{s,l},p_{s,k})|Z_{lk}|^2.
\]
For bounded centered tests, with
$L_iZ=(T_iZ-\Tr(\gamma Z)I)/\sqrt{\lambda_i}$ and
$w_i=(1-\theta)\lambda_i$, one has
\[
 \norm{L_iZ}_i^2
 \le\frac{1+\varepsilon}{1-\theta}\norm{Z}_0^2.
\]
\end{lemma}
\begin{proof}
The exact logarithm identity cancels the linear terms in a one-input
variation and gives
\[
 J_\zeta(\widetilde\rho_i)-J_\zeta(\rho_i)
 =\frac{(1+\varepsilon)w_i}{h_i}
       D(\widetilde\rho_i\Vert\rho_i)
  -\frac1{h_0}D(\widetilde\rho_0\Vert\rho_0)\ge0.
\]
A Hermitian traceless finite eigenblock $A$ is an admissible two-sided
direction. The state eigenvectors spanning its block belong to
$D(W^{5/2})$, so it has finite cubic form moment; faithfulness gives
positivity for small real parameters. The input Hessian is
\[
 Q_i(A)=\sum_{l,k}
       \frac{|A_{lk}|^2}{\ellm(p_{i,l},p_{i,k})}.
\]
For a bounded centered finite-eigenblock test $Z$, use the Gibbs dual
bound
\[
 D(\omega\Vert\rho_0)
 \ge t\Tr\omega Z-\log\Tr e^{\log\rho_0+tZ}.
\]
Only the bounded-test log-partition function is expanded. Its second
derivative is
\[
 \sum_{l,k}\ellm(p_{0,l},p_{0,k})|Z_{lk}|^2.
\]
Optimizing the resulting quadratic bound over $A$ gives
\[
 (1-\theta)^2
 \norm{T_iZ-\Tr(\gamma Z)I}_i^2
 \le(1+\varepsilon)w_i\norm{Z}_0^2.
\]
This step takes no derivative of output entropy along an unbounded
direction.

To justify the optimization on the full trace-zero tangent space, observe
that trace is continuous in the $Q_i$ norm:
\[
 |\Tr A|^2\le\sum_l\frac{|A_{ll}|^2}{p_{i,l}}\le Q_i(A).
\]
Finite eigenblock truncations, followed by subtraction of their trace in
one fixed diagonal entry, are therefore dense in that space. Hermitian
and skew-Hermitian decomposition gives the result for complex tests.

Finally, bounded spectral compressions converge strongly with their
adjoints, as do their unital positive slices. Dominated convergence in
the two arithmetic state norms, together with
$\ellm(a,b)\le(a+b)/2$, identifies the completed maps with the actual
centered slices on bounded observables. Dividing by $\lambda_i$ gives the
asserted constant.
\end{proof}
\section{Cubic regularization: generators, weak defects, and entropy production}
\label{app:domains}

This appendix establishes the domain statements needed for the cubic
penalty $\zeta\Tr\rho W^3$. All mode counts are finite. With $W=1+N$,
write
\[
 \Bcal_p=\{X:W^pXW^p\in\mathfrak T_1\},\qquad
 \norm{X}_p=\norm{W^pXW^p}_1 \quad (p\ge0).
\]
For a positive state, $\rho\in\Bcal_p$ means
$\Tr\rho W^{2p}<\infty$. The preceding Gibbs regularity lemma gives,
at each fixed $\zeta>0$,
\begin{equation}\label{eq:domains-regularity}
 \Tr\rho_iW_i^5<\infty,\qquad
 0\le H_i=-\log\rho_i\le C_iW_i^3.
\end{equation}
The constants may depend on $\zeta$. The output replacement gives the
stronger bound
\[
 H_0\le h_0N_0+n\log(r_0+1)-\log\theta,
\]
because $\rho_0\ge\theta\tau_{r_0}$ and the logarithm is operator
monotone. The finite-mode Bogoliubov graph estimate transfers fifth
moments to the joint output and its retained marginal. No fifth-moment
bound uniform in $\zeta\downarrow0$ is required.

\subsection{Weighted generator and observable pairings}
\label{app:domains-pairings}

\begin{lemma}\label{lem:domains-generator}
For every real $p\ge0$ and fixed $r\ge0$, the thermal generator
\[
 \mathcal L_rX
 =\sum_{j=1}^n\bigl[(r+1)\Dcal[a_j]X+r\Dcal[a_j^*]X\bigr],
 \qquad
 \Dcal[a]X=aXa^*-\tfrac12\{a^*a,X\},
\]
extends boundedly from $\Bcal_{p+1}$ to $\Bcal_p$. Consequently,
under \eqref{eq:domains-regularity},
$\delta_i=\mathcal L_{r_i}\rho_i\in\Bcal_{3/2}$ and
$\Tr\delta_i=0$.
\end{lemma}

\begin{proof}
The number-basis ladder relations show that
\[
 W^pa_jW^{-(p+1)},\quad W^pa_j^*W^{-(p+1)},\quad
 W^pa_j^*a_jW^{-(p+1)},\quad W^pa_ja_j^*W^{-(p+1)}
\]
are bounded. For example, on a number vector of total occupation $M$,
the first two coefficients are bounded by
$\sqrt{m_j}M^p/(M+1)^{p+1}$ and
$\sqrt{m_j+1}(M+2)^p/(M+1)^{p+1}$, respectively.

Write $X=W^{-(p+1)}TW^{-(p+1)}$. Each weighted jump term then factors
as a product of $T\in\mathfrak T_1$ with two bounded ladder factors.
Each anticommutator term uses a bounded number factor on one side and
$W^{-1}$ on the other. This gives the required norm bound on finite
number cutoffs. Since those cutoffs commute with $W$, they are dense
in $\Bcal_{p+1}$, and the bound extends by continuity. Their generators
have trace zero; convergence in $\Bcal_p$ implies trace-norm
convergence, so the trace-zero identity also passes to the limit.
\end{proof}

For $X=X^*\in\Bcal_{3/2}$ and $0\le H\le CW^3$ as forms, define
\begin{equation}\label{eq:domains-pairing}
 \Tr XH
 :=\Tr\bigl[(W^{3/2}XW^{3/2})
              (W^{-3/2}HW^{-3/2})\bigr].
\end{equation}
The second factor is bounded. To justify slicing an unbounded
observable, first decompose the weighted operator:
\[
 Y=W^{3/2}XW^{3/2}=Y_+-Y_-,\qquad
 X_\pm=W^{-3/2}Y_\pm W^{-3/2}.
\]
Then $X=X_+-X_-$ and
\[
 \Tr X_\pm W^3=\Tr Y_\pm<\infty.
\]
Here the positive form trace on the left means
$\Tr(W^{3/2}X_\pm W^{3/2})$. The operators $Y_\pm$ are the positive
parts of the weighted operator; the resulting $X_\pm$ need not be the
positive and negative parts of $X$ itself.

Let $\Phi_i$ be the single-input channel with all other ports fixed,
and let $T_i$ be its normal positive dual slice. The output energy
bound gives $0\le T_iH_0\le C_iW_i$. Apply bounded-observable duality
to $H_0\wedge M$ and each positive operator $X_\pm$. Monotone
convergence, followed by subtraction, gives
\begin{equation}\label{eq:domains-slicing}
 \Tr\Phi_i(X)H_0=\Tr XT_iH_0.
\end{equation}
The energy bound makes all four positive pairings finite, so this
subtraction is legitimate.

\subsection{Covariance of the thermal generator}
\label{app:domains-covariance}

For the amplifier followed by the auxiliary attenuator, the retained
annihilators are
\[
 c_j=\sqrt{\lambda_A}a_j+\sqrt{\lambda_B}b_j^*
                       +\sqrt{\lambda_D}d_j,
 \qquad \lambda_A-\lambda_B+\lambda_D=1.
\]
The auxiliary input $D$ is in $\tau_{r_D}$, and the thermal occupation
balance is
\begin{equation}\label{eq:domains-thermal-balance}
 r_0=\lambda_Ar_A+\lambda_B(r_B+1)+\lambda_Dr_D.
\end{equation}
Write $\gamma$ for the retained state and
$\rho_0=(1-\theta)\gamma+\theta\tau_{r_0}$.

\begin{lemma}\label{lem:domains-covariance}
Under \eqref{eq:domains-regularity},
\begin{equation}\label{eq:domains-covariance}
 \mathcal L_{r_0}\rho_0
 =(1-\theta)\bigl[
      \Phi_A(\mathcal L_{r_A}\rho_A)
     +\Phi_B(\mathcal L_{r_B}\rho_B)\bigr]
 \quad\text{in }\Bcal_{3/2}.
\end{equation}
In particular,
\[
 \Tr\delta_0H_0
 =(1-\theta)\sum_{i=A,B}\Tr\delta_iT_iH_0.
\]
\end{lemma}

\begin{proof}
Use real quadratures $R=(Q_1,P_1,\ldots,Q_n,P_n)$ with
$[Q_j,P_k]=i\delta_{jk}$, and set $W(z)=e^{iz^TR}$. For
$\chi_X(z)=\Tr XW(z)$, direct ladder algebra gives
\begin{equation}\label{eq:domains-weyl-generator}
 \chi_{\mathcal L_rX}(z)
 =-\tfrac12z\cdot\nabla\chi_X(z)
  -\tfrac12(r+\tfrac12)|z|^2\chi_X(z).
\end{equation}
This is first checked on finite number matrices. Equivalently, the
corresponding Gaussian relaxation acts on characteristic functions by
\[
 \chi(z)\longmapsto
 \chi(e^{-t/2}z)
 \exp\bigl[-(r+\tfrac12)(1-e^{-t})|z|^2/2\bigr].
\]
Finite number matrices are dense in $\Bcal_{5/2}$, and
$\mathcal L_r:\Bcal_{5/2}\to\Bcal_{3/2}$ is bounded.
The derivative term in \eqref{eq:domains-weyl-generator} is also
continuous under this convergence, because quadratures are bounded
relative to $W^{1/2}$. Thus the weak identity holds for every
$Y\in\Bcal_{5/2}$. It applies, in particular, to the Gaussian output
of a finite number matrix: the graph bound gives that output a fifth
moment, although its Fock support is generally infinite.

Put $J=\diag(1,-1,\ldots,1,-1)$. For the product input
$\rho_A\otimes\rho_B\otimes\tau_{r_D}$, the output characteristic
function is the joint input characteristic function restricted to
\[
 (z_A,z_B,z_D)
 =\bigl(\sqrt{\lambda_A}z,
         \sqrt{\lambda_B}Jz,\sqrt{\lambda_D}z\bigr).
\]
This restriction formula holds for every joint input operator. It
therefore remains applicable to total-number cutoffs, which need not
be products. On the restricted characteristic function, the sum of the
three drift terms in \eqref{eq:domains-weyl-generator} is
$-z\cdot\nabla/2$. The diffusion coefficient is
\[
 \sum_{s=A,B,D}\lambda_s(r_s+\tfrac12)=r_0+\tfrac12,
\]
by \eqref{eq:domains-thermal-balance} and the signed canonical
relation. This proves covariance on the finite number core when
tested against all Weyl operators.

The full product input has finite fifth moment of total number, since
its commuting number variables satisfy
\[
 1+\sum_sN_s\le\prod_s(1+N_s).
\]
Its finite total-number cutoffs converge in $\Bcal_{5/2}$. The
generator bound sends these cutoffs to convergent expressions in
$\Bcal_{3/2}$, while the Gaussian graph bound makes the full unitary
and partial trace continuous at both weights. Covariance therefore
extends in $\Bcal_{3/2}$. Weyl operators separate trace-class
operators, so the weak calculation identifies the limits. If the
thermal input is also cut off, its cutoff generator must be retained
until this limit is taken; its limit is zero.

Finally,
$\mathcal L_{r_D}\tau_{r_D}=0$ and
$\mathcal L_{r_0}\tau_{r_0}=0$, giving
\eqref{eq:domains-covariance}. Pairing with $H_0$ is continuous in
$\Bcal_{3/2}$ by \eqref{eq:domains-pairing};
\eqref{eq:domains-slicing} then gives the final identity.
\end{proof}

This calculation uses a complete canonical Gaussian transformation.
The invariance of the friction part can also be checked directly from
$\sum_j(\Dcal[a_j]-\Dcal[a_j^*])$, summed over all joint modes.
The diffusion part of a general Bogoliubov channel need not be
isotropic. The scalar balance above applies to the stated annihilation
and creation ports; it does not provide a substitution rule for
arbitrary Gaussian channels.

\subsection{Weak convolution and the complex adjoint}
\label{app:domains-convolution}

For a finite-energy state $\rho_s$, let
$\mu_{s,j}=\Tr\rho_sa_{s,j}$ and
$d_{s,j}=a_{s,j}-\mu_{s,j}I$. Define
\begin{align*}
 q_{s,j}^{\downarrow}(Z)
  &=(r_s+1)\Tr\rho_sd_{s,j}^*Z-r_s\Tr\rho_sZd_{s,j}^*,\\
 q_{s,j}^{\uparrow}(Z)
  &=r_s\Tr\rho_sd_{s,j}Z-(r_s+1)\Tr\rho_sZd_{s,j}.
\end{align*}
Hilbert--Schmidt factorization defines both traces for bounded $Z$.
The functionals vanish on $I$. Taking adjoints gives the complex-linear
identity
\begin{equation}\label{eq:domains-adjoint}
 q_{s,j}^{\uparrow}(Z)
 =-\overline{q_{s,j}^{\downarrow}(Z^*)}.
\end{equation}
The complex conjugation is essential.

Set
\[
 L_iZ=\frac{T_iZ-\Tr(\gamma Z)I}{\sqrt{\lambda_i}},
 \qquad w_i=(1-\theta)\lambda_i.
\]
Pull a retained bounded observable through the Gaussian unitary.
The inverse transform gives retained components
$\sqrt{\lambda_A}c_j^*$ in $a_j^*$,
$-\sqrt{\lambda_B}c_j^*$ in $b_j$, and
$\sqrt{\lambda_D}c_j^*$ in $d_j^*$.
After the corresponding input defects have been subtracted, the
remaining weak commutator has coefficient
\begin{align*}
 &\lambda_A(r_0-r_A)-\lambda_B(r_0+r_B+1)
                         +\lambda_D(r_0-r_D)\\
 &\quad=r_0(\lambda_A-\lambda_B+\lambda_D)
       -[\lambda_Ar_A+\lambda_B(r_B+1)+\lambda_Dr_D]=0.
\end{align*}
The auxiliary thermal defect vanishes. Thus the unsmoothed defect is
\[
 q_{\gamma,j}^{\downarrow}
 =\lambda_Aq_{A,j}^{\downarrow}\circ L_A
  -\lambda_Bq_{B,j}^{\uparrow}\circ L_B.
\]
For the reference $r_0$, write the uncentered functional as
\[
 \widetilde q_\sigma(Z)
 =(r_0+1)\Tr\sigma c_j^*Z-r_0\Tr\sigma Zc_j^*.
\]
Then
\[
 q_\sigma(Z)
 =\widetilde q_\sigma(Z)
  -\overline{\mu_{\sigma,j}}\Tr\sigma Z.
\]
Since $\widetilde q_{\tau_{r_0}}=0$ and
$\mu_0=(1-\theta)\mu_\gamma$, linearity before centering gives
\begin{equation}\label{eq:domains-convolution}
 \begin{aligned}
 q_{0,j}^{\downarrow}(Z)
  ={}&w_Aq_{A,j}^{\downarrow}(L_AZ)
     -w_Bq_{B,j}^{\uparrow}(L_BZ)\\
    &+\theta(1-\theta)\overline{\mu_{\gamma,j}}
           \Tr[(\gamma-\tau_{r_0})Z].
 \end{aligned}
\end{equation}
This determines both the sign and the complex conjugation of the
mixture term.

To justify the discarded-mode commutators, let
\[
 \omega=U(\rho_A\otimes\rho_B\otimes\tau_{r_D})U^*,
 \qquad \gamma=\Tr_{\rm disc}\omega,
\]
be the full joint output and its retained marginal. Compress a
discarded annihilator $e$ in its own output number basis:
\[
 P_K=\one_{N_e\le K},\qquad e_K=P_KeP_K=eP_K.
\]
This compression acts only on the discarded tensor factor, and hence
$[e_K,Z\otimes I]=0$ exactly. Its two Hilbert--Schmidt tails satisfy
\begin{align*}
 \norm{(e-e_K)\sqrt\omega}_2^2
   &=\Tr\omega N_e\one_{N_e>K},\\
 \norm{\sqrt\omega(e-e_K)}_2^2
   &=\Tr\omega(N_e+1)\one_{N_e\ge K}.
\end{align*}
For $e^*$, the corresponding identities have endpoints shifted by at
most one. Finite output energy makes these tails vanish.
Hilbert--Schmidt Cauchy--Schwarz therefore gives convergence of both
trace orderings, and their weak commutator remains zero in the limit.
A joint cutoff in retained and discarded number need not commute with
every retained $Z$, so it cannot be used here.

\subsection{Exact entropy production in logarithmic-mean coordinates}
\label{app:domains-production}

\begin{lemma}\label{lem:entropy-production}
Let $\rho$ be faithful, $H=-\log\rho\le CW^3$, and
$\Tr\rho W^5<\infty$. Fix $r>0$ and $h=\log(1+1/r)$.
In a spectral basis $\rho=\diag(p_l)$, define
\[
 M_{lk}^{\downarrow}=h\ellm(rp_l,(r+1)p_k),\qquad
 M_{lk}^{\uparrow}=h\ellm((r+1)p_l,rp_k),
\]
where $\ellm(x,y)=(x-y)/(\log x-\log y)$ has its continuous value.
On centered observables, use
\[
 \norm{Z}_{M^{\downarrow}}^2
 =\sum_{l,k}M_{lk}^{\downarrow}|Z_{lk}|^2.
\]
The weak defects extend continuously to the completion of this space,
and
\begin{equation}\label{eq:domains-production}
 \frac1h\Tr(\mathcal L_r\rho)H
 =\sum_{j=1}^n\norm{q_j^{\downarrow}}_{M^{\downarrow},*}^2
      -(e'-nr),\qquad
 e'=\Tr\rho N-|\mu|^2.
\end{equation}
Moreover, adjunction is an isometry between the two metrics, and
\[
 \norm{q_j^{\uparrow}}_{M^{\uparrow},*}
 =\norm{q_j^{\downarrow}}_{M^{\downarrow},*}.
\]
\end{lemma}

\begin{proof}
Put $v_{lk}=h^{-1}\log(p_l/p_k)$ and
$K_{lk}=(r+1)p_k-rp_l$. Direct matrix multiplication gives
\[
 q_j^{\downarrow}(Z)
 =\sum_{l,k}K_{lk}\overline{(d_j)_{lk}}Z_{lk},\qquad
 M_{lk}^{\downarrow}=\frac{K_{lk}}{1-v_{lk}},
\]
with the latter equality interpreted continuously at $v_{lk}=1$.
The squared dual norm is therefore
\begin{equation}\label{eq:domains-defect-spectrum}
 \norm{q_j^{\downarrow}}_{M^{\downarrow},*}^2
 =\sum_{l,k}(1-v_{lk})K_{lk}|(d_j)_{lk}|^2.
\end{equation}
On the diagonal, $M_{ll}^{\downarrow}=p_l$, so $I$ has norm one.
Since $q_j(I)=0$, the representing vector is orthogonal to constants;
restricting to centered tests does not change its norm. Also,
$M_{lk}^{\uparrow}=M_{kl}^{\downarrow}$. Together with
\eqref{eq:domains-adjoint}, this proves the adjoint isometry and the
equality of dual norms.

Replacing $a_j$ by $d_j$ changes the generator by a commutator with
$\rho$, whose pairing with a bounded function of $\rho$ is zero.
Evaluating the dissipator diagonally in the spectral basis gives
\begin{equation}\label{eq:domains-entropy-spectrum}
 \frac1h\Tr(\mathcal L_r\rho)H
 =-\sum_{j,l,k}v_{lk}K_{lk}|(d_j)_{lk}|^2.
\end{equation}
All these sums are absolutely convergent. To check this explicitly,
write $E_l=-\log p_l$. The crossed logarithmic sums are
\begin{align*}
 \sum_{l,k}p_kE_l|(d_j)_{lk}|^2
   &=\Tr\rho d_j^*Hd_j,\\
 \sum_{l,k}p_lE_k|(d_j)_{lk}|^2
   &=\Tr\rho d_jHd_j^*.
\end{align*}
The form bound $H\le CW^3$ and the ladder shifts bound each by a
constant times $\Tr\rho W^4$. For an uncrossed sum, take a normalized
spectral eigenvector $u$, with $H$-eigenvalue $E_u$, and use
\begin{gather*}
 E_u\le C\langle W^3\rangle_u,\qquad
 \norm{d_ju}^2+\norm{d_j^*u}^2
       \le C'(1+|\mu_j|^2)\langle W\rangle_u,\\
 \langle W^3\rangle_u\langle W\rangle_u
       \le\langle W^4\rangle_u.
\end{gather*}
The last inequality follows from the nonnegative covariance of two
increasing functions of the same scalar number variable. Thus all
four sums arising from
\[
 |v_{lk}K_{lk}|
 \le h^{-1}(E_l+E_k)\bigl[(r+1)p_k+rp_l\bigr]
\]
are finite. The terms without logarithms require only finite energy.

For the dissipator evaluation, use the bounded spectral truncations
$H_M=H\wedge M$. The bounded positive operators
$W^{-3/2}H_MW^{-3/2}$ increase strongly to
$W^{-3/2}HW^{-3/2}\le CI$. Their traces against the positive parts of
$W^{3/2}\delta W^{3/2}$ converge by monotone convergence, so their
difference converges to \eqref{eq:domains-pairing}. Hence the spectral
evaluation agrees with the trace pairing used in stationarity. The
same estimates justify the representing vector and
\eqref{eq:domains-defect-spectrum}. Their constants may depend on the
fixed state through $\mu$; no uniform high-moment estimate is needed.

Subtracting \eqref{eq:domains-entropy-spectrum} from the sum of
\eqref{eq:domains-defect-spectrum} leaves
\[
 \sum_{j,l,k}K_{lk}|(d_j)_{lk}|^2
 =(r+1)e'-r(e'+n)=e'-nr,
\]
because $[d_j,d_j^*]=I$. This proves
\eqref{eq:domains-production}.
\end{proof}

\subsection{The cubic drift}
\label{app:domains-drift}

The cubic penalty pairs with $\delta\in\Bcal_{3/2}$ through
\eqref{eq:domains-pairing}. Its exact scalar Heisenberg drift is
\begin{align*}
 \mathcal L_r^*(W^3)
  &=(r+1)N\bigl[(W-1)^3-W^3\bigr]
     +r(N+n)\bigl[(W+1)^3-W^3\bigr]\\
  &=-3N^3+3((n+2)r-1)N^2+((9n+6)r-1)N+7nr.
\end{align*}
This polynomial has finite supremum on $N\ge0$. Consequently,
\[
 \sum_i\Tr\delta_iW_i^3\le C
\]
with $C$ independent of $\zeta$. The stationarity cancellation
therefore uses the same entropy-production identity with the cubic
penalty.

\section{Four endpoint comparisons and the twisted logarithmic mean}
\label{app:interpolation}

The four-weight theorem and its analytic construction below are adapted
from OpenAI \citep[Section 2]{OAI}. We retain its finite-parameter test space. The
logarithmic-mean formulation in the main text is an algebraic rewriting
of this result.

The interpolation principle passes from four elementary quadratic-form
comparisons to the weight needed in the proof. At a regularized minimum,
that weight identifies the squared norm of a centered thermal-balance
defect with normalized entropy production plus a centered-energy
correction. We give the comparison argument together with the analytic
representation on which it depends.

Set
\begin{equation}\label{int:fb}
 f(x)=\frac{x}{\sinh x},\qquad
 b(x)=x\coth x,\qquad f(0)=b(0)=1.
\end{equation}
Both functions are positive and even on $\R$. On Hilbert spaces
$\Hh_j$, $0\le j\le k$, fix coordinates in which every weight below
acts by scalar multiplication. A positive weight $X_j$ defines the
possibly unbounded form
\[
 Q_{X,j}(Z)=\sum_{\alpha}X_j(\alpha)|Z_\alpha|^2;
\]
fixed positive coordinate measures may be absorbed into the coordinates.
Let $\Tcal\subset\Hh_0$ be a linear test space, let
$L_i:\Tcal\to\Hh_i$ be linear, and let $w_i>0$ for $1\le i\le k$.
We say that the family $X=(X_j)_{j=0}^k$ \emph{satisfies comparison} if
\begin{equation}\label{int:comparison}
 Q_{X,0}(Z)\ge\sum_{i=1}^k w_iQ_{X,i}(L_iZ)
 \qquad (Z\in\Tcal).
\end{equation}
The sums on the right are nonnegative coordinate sums.

\begin{theorem}[Four-weight interpolation]\label{thm:four-weights}
At every coordinate of every space, let $m>0$ and $x,y\in\R$ be given.
Suppose each $Z\in\Tcal$ is supported on finitely many values of the
parameter tuple $(m,x,y)$, and $\Tcal$ is invariant under scalar
multiplication by functions of this tuple. If the four families
\begin{equation}\label{int:four-weights}
 mf(x)e^x,\qquad mf(x)e^{-x},\qquad
 mf(y)e^y,\qquad mf(y)e^{-y}
\end{equation}
satisfy comparison, then so does
\begin{equation}\label{int:target-weight}
 F=m\frac{f(x)f(y)}{f(x+y)}.
\end{equation}
\end{theorem}

Finite parameter support does not require finitely many nonzero
coordinates. A centered finite matrix, for example, may have an infinite
identity tail whose coordinates all have the same parameter value.
The theorem permits this situation, which occurs in our application.

\subsection{Operations that preserve comparison}\label{int:operations}

The constructions belong to the parallel-sum and operator-mean calculus
of Anderson--Duffin and Kubo--Ando
\citep{AndersonDuffin1969,KuboAndo1980}. We give direct proofs for forms,
including the limits needed for unbounded weights. Throughout this
subsection, auxiliary weights are positive functions of $(m,x,y)$.

Positive linear combinations preserve \eqref{int:comparison}, as do
pointwise limits of such weights. Indeed, each source test has only
finitely many parameter values, so its form converges; Fatou's lemma
then gives the required inequality on the target spaces.

Comparison also persists under the \emph{parallel sum}
\begin{equation}\label{int:parallel}
 X:Y=(X^{-1}+Y^{-1})^{-1}.
\end{equation}
The coordinatewise variational identity is
\[
 (X:Y)|z|^2
 =\min_{u+v=z}\bigl(X|u|^2+Y|v|^2\bigr),\qquad
 u=\frac{Y}{X+Y}z,\quad v=\frac{X}{X+Y}z.
\]
The source minimizers $U,V$ belong to $\Tcal$ by its invariance.
Apply the comparisons for $X$ and $Y$ to these tests. Linearity gives
$L_iU+L_iV=L_iZ$, and the coordinatewise minimum on each target space
gives comparison for $X:Y$. Target minimizers need not belong to a
specified test space.

It follows that comparison is preserved by the logarithmic mean
$\ellm(X,Y)=(X-Y)/(\log X-\log Y)$ and by
$XY/\ellm(X,Y)$, with $\ellm(X,X)=X$. The relevant identities are
\begin{equation}\label{int:log-means}
 \frac{1}{\ellm(X,Y)}
 =\int_0^1\frac{dt}{(1-t)X+tY},\qquad
 \frac{XY}{\ellm(X,Y)}
 =\int_0^1\frac{dt}{t/X+(1-t)/Y}.
\end{equation}
For the first identity, a positive quadrature followed by inversion is
a finite parallel sum: if $q_j>0$ and $V_j>0$, then
\[
 \left(\sum_{j=1}^M\frac{q_j}{V_j}\right)^{-1}
 =(V_1/q_1):\cdots:(V_M/q_M).
\]
Here $V_j=(1-t_j)X+t_jY$ already satisfies comparison. The second
identity is a positive average of weighted parallel sums. Pointwise
limits give the integrals; zero coefficients may be omitted or obtained
by a limit. These steps do not use any rule asserting preservation
under multiplication of weights.

Apply the two operations to each opposite-exponent pair in
\eqref{int:four-weights}. Their logarithmic mean is $m$, so we obtain
comparison for
\begin{equation}\label{int:basic-weights}
 m,\qquad ms,\qquad mt,\qquad s=f(x)^2,\quad t=f(y)^2.
\end{equation}
We next construct an auxiliary weight from these three.

\subsection{A Stieltjes representation}

The function $x\mapsto f(x)^2$ decreases from $1$ to $0$ on
$[0,\infty)$. Define $B$ on $(0,1]$ by
\begin{equation}\label{int:B-definition}
 B\bigl(f(x)^2\bigr)=b(x).
\end{equation}
The role of the auxiliary weight is dictated by the final scalar
minimization. The quadratic in \eqref{int:quadratic} pairs the four
endpoint weights on $\xi\mp\phi$ and $\xi\pm\phi$, then adds
$E|\phi|^2$. Writing $E=me>0$ and $a=b(x)+b(y)$, its minimum is
\[
 \frac m2\left(a-\frac{(x-y)^2}{a+2e}\right)|\xi|^2.
\]
For $x^2\ne y^2$, the addition formula gives
$F/m=(yb(x)+xb(y))/(x+y)$. For this minimum to equal $F|\xi|^2$,
the quadratic construction therefore requires
\[
 (a+2e)(b(x)-b(y))=x^2-y^2,\qquad
 E=\frac{m(t-s)}{2(B(s)-B(t))},\qquad
 s=f(x)^2,\quad t=f(y)^2,
\]
where the last equality uses $b(z)^2=f(z)^2+z^2$.
The final minimization will verify the value in every case. The remaining
issue is to derive comparison for this $E$ from the three known weights.
Initially, for $0<s,t<1$, its reciprocal can be written as
\begin{equation}\label{int:E-integral}
 \frac1E=\frac2m\int_0^1
 -B'\bigl(\theta s+(1-\theta)t\bigr)\,d\theta,
 \qquad s=f(x)^2,\quad t=f(y)^2.
\end{equation}
The next lemma makes this a positive continuous weight also when $s=1$
or $t=1$. More specifically, a Stieltjes representation of $-B'$ will
express $1/E$ as a limit of positive combinations of $1/m$ and
reciprocals of $\theta(ms)+(1-\theta)(mt)+rm$, with $r\ge0$.
The parallel-sum construction will then give comparison for $E$.

\begin{lemma}\label{int:stieltjes}
The function $B$ extends holomorphically to the upper half-plane and
across the positive real axis, is real and strictly decreasing there,
and satisfies $B(1)=1$ and $B'(1)=-1$. There are a constant $c\ge0$
and a positive measure $\nu$ on $[0,\infty)$ such that
\begin{equation}\label{int:stieltjes-form}
 -B'(s)=c+\int_{[0,\infty)}\frac{d\nu(r)}{s+r}
 \quad(s>0),\qquad
 \int_{[0,\infty)}\frac{d\nu(r)}{1+r}<\infty.
\end{equation}
In particular, $-B'(s)>0$ for every $s>0$.
\end{lemma}

\begin{proof}
For $x>0$, put $s=f(x)^2\in(0,1)$. Differentiating
$s=f(x)^2$ and $B(s)=b(x)$ gives
\[
 \frac{ds}{dx}=\frac{2s(1-B)}x,\qquad
 \frac{db}{dx}=\frac{B-s}x.
\]
Since $B(s)=x\coth x>1$, we may define
\[
 R(s)=\frac{1-s}{s(B(s)-1)}.
\]
The derivative identities give
\begin{equation}\label{int:B-derivative}
 -B'(s)=\frac{B(s)-s}{2s(B(s)-1)}
 =\frac12\left(\frac1s+R(s)\right).
\end{equation}
The term $1/s$ is a Stieltjes kernel. We shall obtain the corresponding
representation for $R$ by first extending $B$ through the parametrization
\begin{equation}\label{int:u-parametrization}
 s=\left(\frac{u}{\sin u}\right)^2,\qquad B(s)=u\cot u.
\end{equation}

For $q>0$, let $p_*(q)\in(\pi/2,\pi)$ be the unique solution of
\[
 p_*(q)\tan p_*(q)=-q\tanh q,
\]
and set
\[
 D=\{p+iq:q>0,\ 0<p<p_*(q)\},\qquad
 \mathcal Q=\{z:\Rea z>0,\ \Ima z<0\}.
\]
Existence, uniqueness and continuity of $p_*$ follow because $p\tan p$
increases strictly from $-\infty$ to $0$ on $(\pi/2,\pi)$: its derivative
is $(p+\sin p\cos p)/\cos^2p>0$. Thus $D$ is connected.
The map $a(u)=\sin u/u$ takes $D$ into $\mathcal Q$, since
\begin{align*}
 \Rea a(p+iq)
 &=\frac{p\sin p\cosh q+q\cos p\sinh q}{p^2+q^2}>0,\\
 \Ima a(p+iq)
 &=\frac{p\cos p\sinh q-q\sin p\cosh q}{p^2+q^2}<0.
\end{align*}
For $p>\pi/2$, the first sign is exactly the boundary equation; for
$p\le\pi/2$, it is immediate. For the second sign, use
$\tan p/p>1>\tanh q/q$ when $p<\pi/2$; the case $p\ge\pi/2$
is immediate.

The map is proper into $\mathcal Q$. Its finite boundary pieces map
to the coordinate axes: $p=0$ and $q=0$ map to the positive real axis,
while $p=p_*(q)$ maps to the negative imaginary axis. The limiting
corners $u=0,\pi$ map to $1,0$, respectively. Moreover,
\[
 |a(p+iq)|\ge\frac{\sinh q}{\sqrt{\pi^2+q^2}}
 \longrightarrow\infty\qquad(q\longrightarrow\infty)
\]
uniformly for $0\le p\le\pi$. The inverse image of a compact subset
of $\mathcal Q$ therefore cannot approach the boundary or infinity.
There are no critical points in $D$, because
\begin{equation}\label{int:anti-pick-sign}
 \Ima(u\cot u)
 =\frac{q\sin(2p)-p\sinh(2q)}{\cosh(2q)-\cos(2p)}<0,
\end{equation}
whereas $a'(u)=0$ would imply $u\cot u=1$. The strict inequality
follows from $\sin(2p)\le2p$ and $\sinh(2q)>2q$.

Properness and the inverse function theorem show that $a(D)$ is both
open and relatively closed in $\mathcal Q$, hence equals $\mathcal Q$.
Each fiber is finite. Local inverse neighborhoods of its points give
an evenly covered neighborhood: otherwise, additional inverse points
arbitrarily close to the chosen image point would, by properness,
accumulate at that fiber. Thus $a$ is a covering map. A connected
covering of the simply connected quadrant has one sheet. Indeed,
inverse branches continue along paths through successive evenly
covered neighborhoods, and homotopies make their continuation
independent of the path. It follows that $a:D\to\mathcal Q$ has a
holomorphic inverse.

For $\Ima s>0$, take the branch of $s^{-1/2}$ in $\mathcal Q$ and
define $u=a^{-1}(s^{-1/2})$. Equations
\eqref{int:u-parametrization} and \eqref{int:anti-pick-sign} define a
holomorphic $B$ with $\Ima B<0$. To continue it across a point
$s_0>0$, the preceding bound on $|a|$ first bounds $q$ as $s\to s_0$
from above. Every cluster point of $u$ lies on $p=0$ or $q=0$, since
the curved boundary has purely imaginary image. On these boundary
pieces, $\sinh q/q$ increases strictly from $1$ to $\infty$, and
$\sin p/p$ decreases strictly from $1$ to $0$ for $0<p<\pi$.
The boundary limit is therefore unique: $u=iq$ if $0<s_0<1$, and
$u=p\in(0,\pi)$ if $s_0>1$. The derivatives there are nonzero, so
local analytic inversion continues $B$ across $s_0$. At $s_0=1$,
use $u^2$ as the parameter:
\[
 \left(\frac{u}{\sin u}\right)^2
 =1+\frac{u^2}{3}+O(u^4),\qquad
 u\cot u=1-\frac{u^2}{3}+O(u^4).
\]
This gives $B(1)=1$ and $B'(1)=-1$. The two real parametrizations
also show that $B$ is strictly decreasing on $(0,\infty)$ and agrees
with \eqref{int:B-definition}.

We now use the classical Herglotz representation \citep{Herglotz1911}.
In the required form, if $P$ is holomorphic with $\Ima P\ge0$ in the
upper half-plane and extends holomorphically with real values across
$(0,\infty)$, then
\begin{equation}\label{int:herglotz}
 P(s)=a_0+\beta s+\int_{(-\infty,0]}
 \left(\frac1{r-s}-\frac{r}{1+r^2}\right)d\mu(r),
 \qquad\beta\ge0,
\end{equation}
where $a_0\in\R$, $\mu\ge0$ and
$\int(1+r^2)^{-1}d\mu(r)<\infty$. Analytic continuation and reality
on $(0,\infty)$ localize the standard representation to the negative
real axis. We use this classical result without repeating its
Poisson-kernel proof.

Apply \eqref{int:herglotz} to $P=-B$ and subtract the value at $1$.
The function
\begin{equation}\label{int:G}
 G(s)=\frac{B(s)-1}{1-s}
 =\beta+\int_{(-\infty,0]}
 \frac{d\mu(r)}{(1-r)(s-r)}
\end{equation}
has the removable value $G(1)=1$. It is positive on the positive real
axis. Also, $H(s)=sG(s)$ has nonnegative imaginary part in the upper
half-plane, term by term: $\beta\ge0$ and
$\Ima(s/(s-r))\ge0$ for $r\le0$. The function $H$ has no zero
there. Otherwise, the nonnegative harmonic function $\Ima H$ would
attain zero at an interior point; the minimum principle would force
$H$ to be a real constant, and its positive real-axis values exclude
the constant zero. Hence
\[
 R(s)=\frac1{sG(s)}
\]
continues the real function $R$ holomorphically to the upper half-plane
and across $(0,\infty)$. It is positive on that interval and satisfies
$\Ima(-R)\ge0$.

Apply \eqref{int:herglotz} again, this time to $-R$, and denote its
coefficients by $\widetilde\beta,\widetilde\mu$. For real $s>1$,
\begin{align*}
 0\le R(1)-R(s)
 &=\widetilde\beta(s-1)
 +\int_{(-\infty,0]}
 \left(\frac1{1-r}-\frac1{s-r}\right)d\widetilde\mu(r)\\
 &\le R(1).
\end{align*}
Thus $\widetilde\beta=0$, and monotone convergence gives
$\int(1-r)^{-1}d\widetilde\mu(r)\le R(1)$. We may therefore write
\begin{equation}\label{int:R-stieltjes}
 R(s)=c_0+\int_{(-\infty,0]}\frac{d\widetilde\mu(r)}{s-r},
 \qquad
 c_0=R(1)-\int_{(-\infty,0]}
 \frac{d\widetilde\mu(r)}{1-r}\ge0.
\end{equation}
This identity first follows on the positive real axis. Local uniform
convergence and analytic continuation extend it to the upper
half-plane.

By \eqref{int:B-derivative}, the holomorphic functions $-B'$ and
$\tfrac12(1/s+R(s))$ agree on $0<s<1$. The identity theorem extends
the equality to the upper half-plane and the positive real axis.
Replacing $r$ by $-r$ in \eqref{int:R-stieltjes} now yields
\eqref{int:stieltjes-form}. The term $1/(2s)$ contributes an atom
of mass $1/2$ at zero and gives strict positivity.
\end{proof}

\subsection{The additional weight and the final minimization}

The lemma extends \eqref{int:E-integral} continuously and positively
to all $s,t>0$, including the values in \eqref{int:basic-weights}.
The fundamental theorem of calculus gives
\begin{equation}\label{int:E}
 E=\begin{cases}
 \displaystyle\frac{m(t-s)}{2(B(s)-B(t))},&s\ne t,\\[6pt]
 \displaystyle-\frac{m}{2B'(s)},&s=t.
 \end{cases}
\end{equation}
Lemma~\ref{int:stieltjes} places $E$ within the comparison-preserving
calculus. After substituting \eqref{int:stieltjes-form}, each reciprocal
term has the form
\[
 \frac1{m(\theta s+(1-\theta)t+r)}
 =\frac1{\theta(ms)+(1-\theta)(mt)+rm},
\]
and the constant term is a multiple of $1/m$. Positive finite
quadratures followed by inversion are parallel sums of positive
multiples of these positive linear combinations of $m,ms,mt$.
Truncating the $r$-integral and refining the partitions gives pointwise
convergence for every $s,t>0$: the integrands are continuous on each
bounded interval, and the tail is controlled by
$\int(1+r)^{-1}d\nu(r)<\infty$. The finite-parameter hypothesis on
the source and Fatou's lemma on the targets therefore give comparison
for $E$.

We finish the proof of Theorem~\ref{thm:four-weights} by evaluating
the scalar minimum. For $\xi,\phi\in\C$, define
\begin{equation}\label{int:quadratic}
 \mathcal Q(\xi,\phi)
 =\frac14\sum_{\pm}mf(x)e^{\pm x}|\xi\mp\phi|^2
 +\frac14\sum_{\pm}mf(y)e^{\pm y}|\xi\pm\phi|^2
 +E|\phi|^2.
\end{equation}
Write $a=b(x)+b(y)$ and $e=E/m$. The identity
$f(x)e^{\pm x}=b(x)\pm x$ gives
\[
 \mathcal Q(\xi,\phi)
 =\frac{ma}{2}|\xi|^2
 +m\left(\frac a2+e\right)|\phi|^2
 -m(x-y)\Rea(\overline\xi\phi).
\]
The unique minimizer and its value are
\begin{equation}\label{int:minimizer}
 \phi=\frac{x-y}{a+2e}\xi,\qquad
 \min_\phi\mathcal Q(\xi,\phi)
 =\frac m2\left(a-\frac{(x-y)^2}{a+2e}\right)|\xi|^2.
\end{equation}
If $x^2\ne y^2$, the identity $b(z)^2=f(z)^2+z^2$ and
\eqref{int:E} imply
\[
 (a+2e)(b(x)-b(y))=x^2-y^2.
\]
The minimum in \eqref{int:minimizer} is therefore
\begin{equation}\label{int:minimum-value}
 m\frac{yb(x)+xb(y)}{x+y}|\xi|^2
 =m\frac{f(x)f(y)}{f(x+y)}|\xi|^2,
\end{equation}
where the second equality is the addition formula for $\sinh$, with
continuous values when $x$ or $y$ is zero.

The cases $x^2=y^2$ can be evaluated directly. If $y=x$, the
minimizer is $\phi=0$ and the value is
$mb(x)|\xi|^2=mf(x)^2|\xi|^2/f(2x)$. If $y=-x\ne0$, write
$s=f(x)^2$ and $b=b(x)$. Equations \eqref{int:E} and
\eqref{int:B-derivative} give
\[
 e=\frac{s(b-1)}{b-s},\qquad b+e=\frac{x^2}{b-s}.
\]
Then \eqref{int:minimizer} gives
$m(b-x^2/(b+e))|\xi|^2=ms|\xi|^2$, as required. At $x=y=0$,
we have $E=m/2$, $\phi=0$, and the value is $m|\xi|^2$.
Thus \eqref{int:minimum-value} holds in every case.

For a source test $Z$, let $\Phi$ be its coordinatewise minimizer
in \eqref{int:minimizer}. The invariance assumption gives
$\Phi\in\Tcal$. Apply the four endpoint comparisons to
$Z\mp\Phi$ and $Z\pm\Phi$, with the signs in
\eqref{int:quadratic}, and apply the comparison for $E$ to $\Phi$.
By \eqref{int:minimum-value}, their sum on the source is
$Q_{F,0}(Z)$. The corresponding target sum satisfies
\[
 \sum_iw_i\sum_\alpha
 \mathcal Q_i\bigl((L_iZ)_\alpha,(L_i\Phi)_\alpha\bigr)
 \ge\sum_iw_iQ_{F,i}(L_iZ).
\]
This proves Theorem~\ref{thm:four-weights}.

\paragraph{An exact remainder.}
No commutation of $L_i$ with parameter multipliers is used in the last
step. Completing the square makes this explicit. Label the endpoint
weights $X_\pm=mf(x)e^{\pm x}$ and $Y_\pm=mf(y)e^{\pm y}$, and put
\[
 C=m\left(\frac{b(x)+b(y)}2+\frac Em\right),\qquad
 \kappa=\frac{x-y}{b(x)+b(y)+2E/m}.
\]
The scalar quadratic satisfies
\[
 \mathcal Q(\xi,\phi)=F|\xi|^2+C|\phi-\kappa\xi|^2.
\]
Writing $\Delta_W(Z)=Q_{W,0}(Z)-\sum_iw_iQ_{W,i}(L_iZ)$
and $\Phi=\kappa_0Z$, we obtain
\begin{align*}
 \Delta_F(Z)
 &=\tfrac14\bigl[
   \Delta_{X_+}(Z-\Phi)+\Delta_{X_-}(Z+\Phi)
   +\Delta_{Y_+}(Z+\Phi)+\Delta_{Y_-}(Z-\Phi)\bigr]
   +\Delta_E(\Phi)\\
 &\quad+\sum_iw_i\sum_\alpha C_i(\alpha)
 \bigl|(L_i\Phi)_\alpha-\kappa_i(\alpha)(L_iZ)_\alpha\bigr|^2.
\end{align*}
This identity holds whenever the displayed forms are finite, in
particular on the finite-parameter tests in the theorem. Every term
on the right is nonnegative. Failure of $L_i$ to intertwine the
minimizing scalar multiplier therefore contributes a nonnegative
remainder.
\section{Proof of the thermal Stein bound}\label{app:stein-proof}

We prove Theorem~\ref{thm:stein} first on finite Fock matrices and then pass to finite-energy states. The limiting argument uses trace-class convergence of the ladder residuals, so it imposes no generator-domain assumption on the limiting state.

Finite energy makes every required ladder product trace class. For example,
\[
 a_j\rho=(a_j\rho^{1/2})\rho^{1/2},\qquad
 \norm{a_j\rho^{1/2}}_2^2=\Tr\rho N_j<\infty.
\]
Hilbert--Schmidt factorization therefore applies; the other products use $a_ja_j^*=N_j+1$.

\paragraph{The attenuator semigroup and normal slices.}
Let $P_t$ be the Heisenberg thermal attenuator with transmission $\eta=e^{-t}$ and environment $\tau_r=\omega_r^{\otimes n}$. Its predual $P_t^*$ is a strongly continuous semigroup with generator
\[
 \mathcal L_r\sigma
 =\sum_j\bigl((r+1)\Dcal[a_j]\sigma+r\Dcal[a_j^*]\sigma\bigr),
 \qquad
 \Dcal[a]\sigma=a\sigma a^*-\tfrac12\{a^*a,\sigma\}.
\]
For a finite Fock matrix $\sigma$, its characteristic function obeys
\[
 \chi_{P_t^*\sigma}(\xi)
 =\chi_\sigma(e^{-t/2}\xi)
   \exp\!\left[-\tfrac12(r+\tfrac12)(1-e^{-t})\abs{\xi}^2\right].
\]
Direct ladder algebra gives
$\partial_t\chi_{P_t^*\sigma}=\chi_{P_t^*\mathcal L_r\sigma}$.
The operator $\mathcal L_r\sigma$ has finite rank, and trace-class strong continuity makes
$\int_0^tP_s^*\mathcal L_r\sigma\,ds$ a Bochner integral. Integrating the characteristic-function identity and using uniqueness of Weyl characteristic functions yields
\[
 P_t^*\sigma-\sigma=\int_0^tP_s^*\mathcal L_r\sigma\,ds.
\]
Strong continuity now gives the trace-norm derivative at zero. Thus finite Fock matrices belong to the generator domain.

The beam splitter is strongly continuous at transmission one and zero. At zero transmission the channel replaces every state by $\tau_r$, and hence, for every state $\sigma$,
\begin{equation}\label{eq:stein-endpoints}
 P_t^*\sigma\longrightarrow\sigma\quad(t\downarrow0),\qquad
 P_t^*\sigma\longrightarrow\tau_r\quad(t\to\infty)
\end{equation}
in trace norm.

For a bounded joint operator $X$ and a trace-class environment operator $A$, the notation
\[
 \Tr_B[(I\otimes A)X]=(\id\otimes\varphi_A)(X),
 \qquad \varphi_A(Y)=\Tr AY,
\]
denotes a normal slice. Its norm is at most $\norm{A}_1\norm{X}_\infty$; the joint product need not be trace class.

\paragraph{Smoothing of bounded observables.}
Fix $t>0$ and a bounded observable $Z$, and set
$X=U_\eta^*(Z\otimes I)U_\eta$. In one system--environment pair the retained and discarded annihilators are
\[
 c=\sqrt\eta\,a+\sqrt{1-\eta}\,b,\qquad
 d=-\sqrt{1-\eta}\,a+\sqrt\eta\,b.
\]
Write $D_A(z)=e^{za^*-\overline z a}$ for a system displacement, and similarly for the environment.
Displacing the system input by $z$ and the environment input by
$w=\sqrt{\eta/(1-\eta)}\,z$ produces the same retained displacement. Their difference acts only on the discarded mode, so
\[
 D_A(z)^*X D_A(z)=D_B(w)^*X D_B(w).
\]
Taking the thermal slice and moving the environment displacement onto the density gives the exact identity
\[
 D_A(z)^*(P_tZ)D_A(z)
 =\Tr_B\!\left[(I\otimes D_B(w)\tau_rD_B(w)^*)X\right].
\]
The displacement orbit of the thermal density is trace-norm differentiable, as follows also from its geometrically decaying Fock coefficients. Differentiate with respect to $\overline z$ at zero, as a form on finite Fock vectors. The resulting weak commutator has the bounded extension
\[
 [a_j,P_tZ]
 =\sqrt{\frac\eta{1-\eta}}\,
   \Tr_B\!\left[(I\otimes[\tau_r,b_j])X\right].
\]
Differentiation with respect to $z$ gives the corresponding statement for $a_j^*$.

The one-mode commutator $[\omega_r,b]$ is a weighted shift. For
$p_m=r^m/(r+1)^{m+1}$, its singular values are
$\sqrt{m+1}(p_m-p_{m+1})$. Therefore
\[
 \norm{[\omega_r,b]}_1
 =\frac1{r+1}\sum_{m\geq0}p_m\sqrt{m+1}
 =\kappa_r\leq\frac1{\sqrt{r+1}}.
\]
At $r=0$, the thermal state is the vacuum and the only nonzero singular value is one, so $\kappa_0=1$. The other environment modes have trace one. Thus both ladder commutators satisfy
\begin{equation}\label{eq:stein-smoothing}
 \norm{[a_j,P_tZ]}_\infty,\ \norm{[a_j^*,P_tZ]}_\infty
 \leq\kappa_r\sqrt{\frac{e^{-t}}{1-e^{-t}}}\,\norm{Z}_\infty.
\end{equation}
This is the thermal specialization of the smoothing calculation of Gao--Rouz\'e \citep[Proposition 6.4 of the preprint]{GaoRouze2024}. The displacement identity above supplies the extension to every bounded $Z$.

\paragraph{The generator pairing and its integral.}
Suppose first that $\rho$ has finite Fock support. For the residuals
$R_j=(r+1)\rho a_j^*-r a_j^*\rho$, direct expansion gives
\[
 \mathcal L_r\rho
 =\tfrac12\sum_j\bigl([a_j,R_j]+[R_j^*,a_j^*]\bigr).
\]
Each residual has finite support up to one ladder step, so it can be paired with the bounded weak commutators in \eqref{eq:stein-smoothing}. Writing $\delta_j=\norm{R_j}_1$, we obtain, for $\norm{Z}_\infty\leq1$,
\begin{align*}
 \left|\frac{d}{dt}\Tr\rho P_tZ\right|
 &=\left|\Tr(\mathcal L_r\rho)P_tZ\right|\\
 &\leq\kappa_r\sum_j\delta_j
       \sqrt{\frac{e^{-t}}{1-e^{-t}}}.
\end{align*}
The two commutator estimates combine with the prefactor $1/2$. Since
\[
 \int_0^\infty\sqrt{\frac{e^{-t}}{1-e^{-t}}}\,dt
 =\int_0^1\frac{du}{\sqrt{u(1-u)}}=\pi,
\]
integration and \eqref{eq:stein-endpoints} give
$|\Tr(\rho-\tau_r)Z|\leq\pi\kappa_r\sum_j\delta_j$.
Trace duality, followed by Cauchy--Schwarz, proves \eqref{eq:stein-bound} for finite-support states. The norm convention is the full trace norm, so no additional factor of two appears.

\paragraph{Finite-energy closure and centered norms.}
Let $P_K=\one_{N\leq K}$ and
$\rho_K=P_K\rho P_K/\Tr(P_K\rho)$, choosing $K$ with positive denominator. Put $W=1+N$. Finite energy means that $T=W^{1/2}\rho W^{1/2}$ is trace class. Since $P_K$ commutes with $W$,
\[
 W^{1/2}\rho_KW^{1/2}
 =\frac{P_KTP_K}{\Tr(P_K\rho)}\longrightarrow T
 \quad\text{in trace norm}.
\]
Every operator $a_jW^{-1/2}$, $a_j^*W^{-1/2}$ and its adjoint is bounded. Factoring each ladder product around
$W^{1/2}(\rho_K-\rho)W^{1/2}$ therefore proves
$R_j(\rho_K)\to R_j(\rho)$ in trace norm. Passing to the limit in the finite-support bound proves the theorem for every finite-energy state.

Finally, assume $r>0$ and faithfulness, and let $q_j^\downarrow$ be the centered functional. For any contraction $U$, put
$Z=U-\Tr(\rho U)I$. The metric bound \eqref{eq:metric-bounds} and the arithmetic upper bound for the logarithmic mean give
\[
 \norm{Z}_{M^\downarrow}^2
 \leq\frac{h(r)(r+1)}2
       \bigl(\Tr\rho ZZ^*+\Tr\rho Z^*Z\bigr)
 \leq h(r)(r+1).
\]
Bounded spectral compressions justify using $Z$ in the completed weighted space. Since $q_j^\downarrow(I)=0$, taking the supremum over $U$ yields
\[
 \delta_{c,j}
 \leq\sqrt{h(r)(r+1)}\,
       \norm{q_j^\downarrow}_{M^\downarrow,*}.
\]
If $Q_{c,j}$ represents the centered functional and $\mu_j=\Tr\rho a_j$, then
$R_j=Q_{c,j}+\overline{\mu_j}\rho$.
This identity and Cauchy--Schwarz give \eqref{eq:stein-centered}.

\end{document}